\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs,array}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{aliascnt}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\newcommand{\LP}{\operatorname{LP}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Excl}{\mathsf E}
\setlist[enumerate]{label=(\roman*),leftmargin=2.1em,itemsep=0.2em,topsep=0.4em}

\hypersetup{pdftitle={Additive rounding in exact-volume bin packing},
 pdfauthor={Ruixue Yuan and Zhenyu Sun},
 pdfsubject={Pattern dimension, zero-sum matchings and the configuration LP},
 pdfkeywords={bin packing, configuration linear programming, integrality gap, hypergraph matching}}
\title{Additive rounding in exact-volume bin packing}

\author[1]{Ruixue Yuan}
\author[2]{Zhenyu Sun}
\affil[1]{School of Economics and Management,\protect\linebreak[4]
Beijing University of Chemical Technology, Beijing 100029, China}
\affil[2]{School of Mathematics and Statistics,\protect\linebreak[4]
Northeastern University at Qinhuangdao, Qinhuangdao, Hebei 066004, China}
\date{December 14, 2026}
\begin{document}
\maketitle
\footnotetext[1]{\href{mailto:yuanruixue@buct.edu.cn}{yuanruixue@buct.edu.cn}\quad
\href{https://orcid.org/0009-0006-4774-6290}{ORCID 0009-0006-4774-6290}}
\footnotetext[2]{Corresponding author.
\href{mailto:sunzhenyu@neuq.edu.cn}{sunzhenyu@neuq.edu.cn}\quad
\href{https://orcid.org/0009-0009-6587-8221}{ORCID 0009-0009-6587-8221}}

\begin{abstract}
Consider \(Rm\) items of sizes in \((1/(R+1),1/(R-1))\) with total
size and configuration LP value both equal to \(m\). For each fixed
\(R\ge3\) we reduce arbitrary bin packing to this class with constant
loss in the additive gap. Even for sizes arbitrarily close to \(1/R\),
it is NP-hard to distinguish a perfect packing from a gap exceeding
\(c_R\log^*m\) for some \(c_R>0\). The reduction fills fractional
bins with dyadic items and reserves two bins to preserve perfect
packings. For an integer \(s\ge1\), consider multiplicity vectors that are nonnegative combinations
of full patterns with at most \(s\) nonintegral coefficients. The
maximum gap is attained on \(O_R(s)\) items and can be computed in
\(2^{O_R(s\log(s+1))}\) time. For triples it is zero for \(s\le5\)
and one for \(6\le s\le11\). Seven distinct sizes are necessary and
sufficient for a positive gap. On a finite set of labels with possibly repeated
real values, take all zero-sum triples as edges. If an edge exists,
the fractional matching number is at most twice the matching number
minus \(1/5\), with equality on seven labels.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}

If the total size of the items equals the value of the configuration
linear program, every bin in an optimal fractional packing is full.
Allowing some unused capacity can sharply increase the
number of disjoint triples that fit. We construct instances with
fractional optimum \(6B\) in which at most \(4B\) disjoint triples
fill a bin exactly, yet \(6B+1\) bins suffice for all items. The
distinction between full and merely feasible bins is central to the
additive integrality gap.

The configuration LP goes back to Gilmore and Gomory
\cite{GilmoreGomory1961}. Karmarkar and Karp
\cite{KarmarkarKarp1982}, Rothvo\ss\ \cite{Rothvoss2013}, and
Hoberg and Rothvo\ss\ \cite{HobergRothvoss2017} successively reduced
the additive upper bound to logarithmic order. OpenAI
\cite[Theorem~1.2]{OpenAI2026} constructed unbounded gaps with at most
five items per bin. Doron-Arad \cite{DoronArad2026} proved a quantitative
lower bound and additive hardness with sizes arbitrarily close to
\(1/3\). These size restrictions alone do not force exact volume.
Mehta \cite{Mehta2026} established unboundedness under the extra
volume equality. Our starting point for the low-dimensional bounds,
the finite exclusions and the separated examples is the three-item
analysis in \cite{YTS2026}. We give the arguments and the integer
certificates needed here.

\subsection{The two matching problems}

For triples we consider
\begin{equation}\label{eq:class}
 |V|=3m,\qquad \frac14<s_v<\frac12\quad(v\in V),\qquad
 \sum_{v\in V}s_v=\LP(I)=m,\qquad m\in\Z_{>0}.
\end{equation}
The items in \(V\) are labelled, and \(\OPT\) denotes the fewest unit bins in a packing. Every configuration must use actual
items. Write \(a_v=s_v-1/3\), and let \(\nu_0\) and \(\nu_{\le0}\)
be the maximum numbers of disjoint triples with centered sum zero and
at most zero, respectively. A perfect packing requires \(\nu_0=m\).
For a packing with some slack, the decisive quantity is instead
\begin{equation}\label{eq:intro-formula}
       \OPT(I)-m=\left\lceil\frac{m-\nu_{\le0}(I)}2\right\rceil .
\end{equation}
Indeed, the items outside a maximum feasible triple matching can be
paired. \Cref{sec:formulation} proves this identity and its fractional
counterpart.

Group the distinct centered values \(\beta_1,\ldots,\beta_t\) into
types with multiplicities \(n\in\Z_{>0}^t\). The full patterns and
their polytope are
\begin{equation}\label{eq:intro-polytope}
 \Zcal_I=\{p\in\Z_{\ge0}^t:\one^Tp=3,\ \beta^Tp=0,\ p\le n\},
 \qquad \Pcal_I=\conv\Zcal_I.
\end{equation}
Write \(d(I)=\dim\Pcal_I\) for its affine dimension. Exact volume
and fractional optimality give \(n\in m\Pcal_I\). We measure how
many coefficients must be rounded by setting
\begin{equation}\label{eq:rho}
 \rho(I)=\min\left\{|\{p:y_p\notin\Z\}|:
           \sum_{p\in\Zcal_I}y_pp=n,\ y_p\ge0\right\}.
\end{equation}
Integral coefficients are free in this count. In particular
\(\rho=0\) is equivalent to a perfect packing. A sparse convex
representation gives \(\rho\le d+1\), but even a large simplex can
have a demand vector representable integrally.

\subsection{Exact gap values for small parameters}

\begin{theorem}\label{thm:main}
Let \(I\) satisfy \eqref{eq:class}.
\begin{enumerate}
\item If \(\rho(I)\le5\), then \(\nu_0(I)=m\) and \(\OPT(I)=m\).
\item If \(\rho(I)\le11\), then \(\nu_{\le0}(I)\ge m-2\)
and \(\OPT(I)\le m+1\).
\end{enumerate}
\end{theorem}

Write \(\Delta_d\) for the supremum of \(\OPT-m\) over
\eqref{eq:class} with \(d(I)\le d\), and \(\Phi_k\) for its
counterpart under \(\rho(I)\le k\).
\begin{corollary}\label{cor:exact-gaps}
For nonnegative integer parameters,
\[
 \Delta_d=\begin{cases}0&d\le4,\\1&5\le d\le10,\end{cases}
 \qquad
 \Phi_k=\begin{cases}0&k\le5,\\1&6\le k\le11.\end{cases}
\]
Seven is the smallest number of distinct sizes permitting a positive gap.
\end{corollary}

We remove the integer parts of a fractional representation. A repeated
value in a full triple determines the third value, so the patterns with
a repetition form directed paths. This gives a structural proof of
integrality through five fractional columns. For the additive-one bound
we obtain seven finite matrix exclusions. We prove one extremal case
directly and supply a reproducible enumeration of all seven
(\cref{sec:remainders,sec:integral,sec:ten,app:enumeration}).

A separate argument in \cref{sec:small} gives
\(\OPT-m\le\lfloor(m-1)/4\rfloor\) without any restriction on the
types. A half-integral representation with \(k\) nonintegral
coefficients gives the stronger bound
\(\lfloor\min\{k,m\}/6\rfloor\). The examples in \cref{sec:examples}
show why both the original matching and its remainder matter.

\begin{theorem}\label{thm:family-intro}
For every integer \(B\ge1\) there is a rational instance \(I_B\)
satisfying \eqref{eq:class} with
\[
 m=6B,\quad d=6B-1,\quad \rho=6B,\quad
 \nu_0=4B,\quad \nu_{\le0}=6B-1,\quad \OPT=6B+1 .
\]
The full-pattern polytope is a simplex. Its unique coefficient vector
is half-integral, and the floor remainder has \(9B\) items and
zero-sum matching number \(B\).
\end{theorem}

For \(B=2\) this gives a twelve-column obstruction to the containment
condition used for \cref{thm:main}. The bound on the gap itself still
holds for that example. Rietz, Scheithauer and Terno
\cite{RietzScheithauerTerno2002} constructed families failing the
integer round-up property. Caprara et al.\ \cite{Caprara2015} used
the Petersen graph to construct small examples. Eisenbrand,
P\'alv\"olgyi and Rothvo\ss\ \cite{EisenbrandPalvolgyiRothvoss2013}
studied limitations of rounding via permutation discrepancy.

\subsection{Fixed cardinality and exact volume}

For \(R\ge3\) we consider \(Rm\) items in
\((1/(R+1),1/(R-1))\) with volume and fractional optimum both
\(m\). Every set of fewer than \(R\) items fits and a full bin has \(R\) items.
Centering at \(1/R\) extends \(d,\rho\) to this setting. Two
constructions give complementary results.

\begin{itemize}
\item \emph{Small witnesses.} A floor remainder can lack enough copies
to realize its own fractional patterns. Restoring selected whole bins
gives a subinstance with exactly the same \(\rho\), no larger dimension
and at least the original gap. For triples with \(\rho>0\) this needs
at most \(3\lceil4\rho/3\rceil\) items. For every fixed \(R\), the
maximum gap under either \(d<s\) or \(\rho\le s\) is computable in
\(2^{O_R(s\log(s+1))}\) time (\cref{sec:finite}). Here the instance
itself ranges over all allowed sizes and demands. The fixed-type
algorithm of Goemans and Rothvo\ss\ \cite{GoemansRothvoss2020}
addresses the optimum of a specified instance.
\item \emph{Large gaps.} We complete the volume of fractional triple
packings using dyadic items and two extra bins. Combined with
Doron-Arad's finite-state reduction and an exact change of cardinality,
this transfers general bin packing to the exact-volume class.
For fixed \(R\), both extremal gaps above lie between
\(\Omega_R(\log^*s)\) and \(O_R(\log(s+1))\). Distinguishing
\(\OPT=m\) from \(\OPT>m+\eta_R\log^*m\) is NP-hard for some
\(\eta_R>0\), even with all sizes arbitrarily close to \(1/R\)
(\cref{sec:questions,sec:transfer}).
\end{itemize}

\section{Zero-sum triples and the configuration relaxation}\label{sec:formulation}

\subsection{Configuration linear programming and LP tightness}

For a positive integer \(t\), write \([t]=\{1,\ldots,t\}\).
Vector inequalities are coordinatewise, \(e_u\) is a standard unit
vector, and \(\supp x=\{u:x_u\ne0\}\). A configuration of a labelled
instance \(I=(V,s)\) is a subset \(C\subseteq V\) with
\(\sum_{v\in C}s_v\le1\). Write \(\Ccal(I)\) for the family of
configurations. The configuration linear program is
\begin{equation}\label{eq:lp}
\begin{aligned}
 \LP(I)=\min\quad&\sum_{C\in\Ccal(I)}x_C\\
 \text{subject to}\quad&\sum_{C\ni v}x_C\ge1 &&(v\in V),\\
 &x_C\ge0 &&(C\in\Ccal(I)).
\end{aligned}
\end{equation}
A packing is a partition of \(V\) into configurations. Deleting unused
items from configurations shows that the corresponding integer covering
problem has the same optimum \(\OPT(I)\).

For a real assignment \(a:V\to\R\), put
\(a(U)=\sum_{v\in U}a_v\) and define the three-uniform hypergraphs
\[
 H_0(a)=\{e\in\tbinom V3:a(e)=0\},\qquad
 H_{\le0}(a)=\{e\in\tbinom V3:a(e)\le0\}.
\]
A matching is a family of disjoint edges. Its maximum size is denoted by
\(\nu\). A fractional matching assigns nonnegative weights to the edges
so that the incident weights sum to at most one at each vertex. It is
perfect when every such sum equals one. Its maximum total edge weight is
\(\nu^*\). We use \(\nu_0(a)=\nu(H_0(a))\) and
\(\nu_{\le0}(a)=\nu(H_{\le0}(a))\), or the argument \(I\) when
\(a_v=s_v-1/3\).

\begin{lemma}\label{lem:tight}
Let \(m\) be a positive integer. Suppose \(|V|=3m\), \(1/4<s_v<1/2\), and \(\sum_v s_v=m\).
Then \(\LP(I)=m\) if and only if \(H_0(a)\) has a fractional
perfect matching, where \(a_v=s_v-1/3\). Every optimum solution of
\eqref{eq:lp} of value \(m\) has tight covering constraints and is
supported on triples of total size one.
\end{lemma}
\begin{proof}
For every feasible \(x\),
\[
 m=\sum_v s_v
 \le\sum_v s_v\sum_{C\ni v}x_C
 =\sum_Cx_C\sum_{v\in C}s_v
 \le\sum_Cx_C.
\]
At objective value \(m\), equality holds throughout. Positivity of
every \(s_v\) makes each covering constraint tight. Every configuration
of positive weight has total size one. Such a configuration has exactly
three items, since pairs have total size less than one and four items have
total size greater than one. Its centered sum is zero.
Conversely, the vertex equations of a fractional perfect matching give
\(3\sum_e x_e=|V|=3m\). Its weights are feasible in \eqref{eq:lp}
and attain the volume lower bound.
\end{proof}

\subsection{The integer optimum}

\begin{proposition}\label{prop:exact}
Under the size and total-volume assumptions of \cref{lem:tight},
\begin{equation}\label{eq:exact}
 \OPT(I)=m+\left\lceil\frac{m-\nu_{\le0}(I)}2\right\rceil.
\end{equation}
Thus \(\OPT(I)\le m+K\) is equivalent to
\(\nu_{\le0}(I)\ge m-2K\) for every integer \(K\ge0\).
\end{proposition}
\begin{proof}
Let \(q=\nu_{\le0}(I)\). A matching of size \(q\), followed by
pairing the remaining items, uses
\[
 q+\left\lceil\frac{3m-3q}{2}\right\rceil
 =m+\left\lceil\frac{m-q}{2}\right\rceil
\]
bins. Conversely, a packing with \(T\) triples has \(T\le q\).
Its other \(3m-3T\) items require at least
\(\lceil(3m-3T)/2\rceil\) bins. The resulting bound
\(m+\lceil(m-T)/2\rceil\) is at least the right-hand side of
\eqref{eq:exact}. The final equivalence follows by taking ceilings of
integers divided by two.
\end{proof}

\begin{lemma}\label{lem:average}
If \(|U|\ge3\) and \(a(U)=0\), then \(U\) contains a triple
of nonpositive sum.
\end{lemma}
\begin{proof}
Each vertex belongs to \(\binom{|U|-1}{2}\) triples, so
\[
 \sum_{T\in\binom U3}a(T)=\binom{|U|-1}{2}a(U)=0.
\]
At least one summand is nonpositive.
\end{proof}

For any finite assignment \(a\), choose \(\varepsilon>0\) small enough
that \(s_v=1/3+\varepsilon a_v\) lies in \((1/4,1/2)\) for every
\(v\). This rescaling preserves the sign of every triple sum in
centered coordinates. If \(|V|=3m\) and \(H_0(a)\) has a fractional
perfect matching, summing the zero-sum edge equations with the matching
weights gives \(a(V)=0\). The resulting sizes have total \(m\), so
\cref{lem:tight} applies.

\subsection{Multiplicity patterns and their polytope}

Let \(\beta=(\beta_1,\ldots,\beta_t)^T\) list the distinct centered
values, and let \(n_u\) be their multiplicities. A pattern is a
nonnegative integer vector with coordinate sum three. It represents an
actual triple precisely when it is bounded by \(n\). We use
\(\Zcal_I\) and \(\Pcal_I\) from \eqref{eq:intro-polytope}.

\begin{lemma}\label{lem:compression}
The hypergraph \(H_0(a)\) has a fractional perfect matching if and only
if
\begin{equation}\label{eq:representation}
 n=\sum_{p\in\Zcal_I}y_pp,\qquad y_p\ge0.
\end{equation}
Every such representation has \(\sum_p y_p=m\). Equivalently,
\(n\in m\Pcal_I\).
\end{lemma}
\begin{proof}
Aggregate the weights of a labelled fractional perfect matching by their
patterns. This gives \eqref{eq:representation}. Conversely, pattern
\(p\le n\) has
\(N(p)=\prod_u\binom{n_u}{p_u}>0\) labelled realizations.
Distribute its weight \(y_p\) uniformly among them. A fixed item of
class \(u\) occurs in the proportion \(p_u/n_u\) of these
realizations, including proportion zero if \(p_u=0\). Its resulting
degree is \(\sum_p y_pp_u/n_u=1\). Summing coordinates in
\eqref{eq:representation} gives \(3m=3\sum_p y_p\).
\end{proof}

For an integer multiplicity vector \(b\ge0\), let
\[
 \mathcal Q(b,\beta)=\{q\in\Z_{\ge0}^t:
 \one^Tq=3,\ \beta^Tq\le0,\ q\le b\}.
\]
Then
\begin{equation}\label{eq:pattern-packing}
 \nu_{\le0}(b,\beta)=
 \max\left\{\sum_qz_q:\sum_qz_qq\le b,\quad
 z_q\in\Z_{\ge0},\quad q\in\mathcal Q(b,\beta)\right\}.
\end{equation}
Indeed, a labelled matching supplies the counts \(z_q\). Conversely,
the coordinate inequalities allow distinct labels to be assigned to all
positions of each type. This observation will also be used when \(b\)
is an integer remainder.

\section{Fractional columns and integer remainders}\label{sec:remainders}

\subsection{Independent patterns and complementary multiplicities}

\begin{lemma}\label{lem:sparse}
If \(n\in m\Pcal_I\) and \(d=\dim\Pcal_I\), then
\[
 n=\sum_{j=1}^{\ell}\alpha_jp_j,\qquad
 \alpha_j>0,\quad \sum_j\alpha_j=m,\quad \ell\le d+1,
\]
for affinely independent \(p_j\in\Zcal_I\). These columns are
also linearly independent.
\end{lemma}
\begin{proof}
Choose a convex representation of \(n/m\) with the fewest positive
coefficients. An affine dependence among its patterns would give real
numbers \(z_j\), not all zero, with \(\sum_jz_jp_j=0\) and
\(\sum_jz_j=0\). Subtracting a suitable positive multiple of \(z\)
from the coefficient vector preserves nonnegativity and makes at least one
coefficient zero. This contradicts minimality. An affinely independent
set in a \(d\)-dimensional affine space has at most \(d+1\) members.
Finally, every linear dependence among these patterns has coefficient
sum zero, since each column has coordinate sum three. It is therefore
an affine dependence.
\end{proof}

For the remainder argument, choose a representation with the fewest
nonintegral coefficients. Its fractional columns are linearly independent.
Indeed, if they were dependent, vary only these coefficients along a
nonzero dependence until the first coefficient reaches an adjacent
integer. No coefficient becomes negative, the represented vector stays
fixed, and the fractional count decreases. This gives an independent
set of \(k=\rho(I)\) fractional columns, regardless of the number
of integral coefficients. The argument also works for any common
column sum \(R\).

Write \(\widetilde P=(p_1\ \cdots\ p_\ell)\) for all patterns of
positive weight in this minimizing representation. Denote their
coefficients by \(\alpha_j\) and put \(b_j=\lfloor\alpha_j\rfloor\). Since
\(\widetilde P b\le n\), we can pack \(b_j\) disjoint copies of each
pattern. The remaining multiplicities are \(r=n-\widetilde P b\).
Discard the columns with integral coefficients. Relabel the others and let
\(\lambda_j\) be the fractional part of the corresponding coefficient. Then
\begin{equation}\label{eq:remainder}
 P=(p_1\ \cdots\ p_k),\qquad r=P\lambda,\qquad
 0<\lambda_j<1,\qquad h=\one^T\lambda\in\Z.
\end{equation}
Thus \(3h\) items remain, and \(m-h\) zero-sum triples have
already been packed. The case \(k=0\) is an integral packing.
Restrict all vectors to the rows used by \(P\), and define
\begin{equation}\label{eq:complement}
 \mu=\one-\lambda,\qquad \kappa=P\mu=P\one-r.
\end{equation}
We call \(\kappa\) the complementary multiplicity vector.

\begin{lemma}\label{lem:window}
For a nonempty remainder whose centered values are not all zero,
\begin{align}
 &r,\kappa\in\Z_{>0}^t,\quad \rank P=k,\quad
 \beta^TP=0,\quad \beta^Tr=\beta^T\kappa=0,\label{eq:identities}\\
 &\one^Tr=3h,\quad \one^T\kappa=3(k-h),\quad
 k+1\le t\le\min\{3h,3(k-h)\},\quad 3h\le2k-1.
 \label{eq:window}
\end{align}
\end{lemma}
\begin{proof}
The remainder \(r\) is integral by construction, as is
\(\kappa=P\one-r\). Each retained row contains a positive entry,
so \(P\lambda\) and \(P\mu\) are strictly positive there.
Deleting unused rows does not alter column rank. All remaining identities
follow from the column sums and the zero-sum equations.

The nonzero vector \(\beta\) belongs to \(\ker P^T\), giving
\(t\ge k+1\). Positive integrality bounds \(t\) by each of
\(\one^Tr\) and \(\one^T\kappa\). In particular,
\(k+1\le3(k-h)\), which is equivalent to \(3h\le2k-1\).
\end{proof}

If all remaining values are zero, group them into arbitrary triples.
For a general remainder, an integer vector \(z\ge0\) specifies
available pattern copies exactly when \(Pz\le r\). In particular,
if \(J\subseteq\{1,\ldots,k\}\) satisfies
\begin{equation}\label{eq:containment}
 |J|=h-3,\qquad \sum_{j\in J}p_j\le r,
\end{equation}
then these patterns give \(h-3\) disjoint zero-sum triples. The
remaining nine items have total centered value zero, so
\cref{lem:average} gives one further nonpositive-sum triple. This yields
\(h-2\) triples in the remainder and \(m-2\) in the original
instance. Repeated entries in a pattern make the coordinate inequalities
in \eqref{eq:containment} essential.

\subsection{Intersections and repeated values}

\begin{lemma}\label{lem:overlap}
Distinct zero-sum patterns on distinct value classes satisfy
\begin{equation}\label{eq:overlap}
 \sum_u\min\{p_{ui},p_{uj}\}\le1\qquad(i\ne j).
\end{equation}
\end{lemma}
\begin{proof}
If the sum were at least two, choose an integer vector \(q\) of
coordinate sum two with \(q\le p_i,p_j\). Write
\(p_i-q=e_u\) and \(p_j-q=e_v\). Their zero-sum equations give
\(\beta_u=\beta_v\), hence \(u=v\) and \(p_i=p_j\).
\end{proof}

In particular, two distinct columns can be positive together in at most one
row. At most one entry equal to two can occur in a given row. A row
containing an entry three has no entry two. A pure pattern \(3e_u\)
requires \(\beta_u=0\), so there is at most one pure pattern.

For each pattern \(2e_u+e_v\), with \(u\ne v\), draw the
directed edge \(u\to v\) on the value classes.
\begin{lemma}\label{lem:paths}
These directed edges form vertex-disjoint directed paths. They do not
meet the row of a pure pattern.
\end{lemma}
\begin{proof}
The equation for such a pattern is \(\beta_v=-2\beta_u\).
Distinct values make both the successor and the predecessor of any vertex
unique. A directed cycle of length \(j\) would give \(\beta_u=(-2)^j\beta_u\). Every value on it would be zero,
contrary to distinctness. If an edge met the zero-value row, its other
endpoint would also have value zero. Thus the components containing edges
are directed paths disjoint from the zero-value row.
\end{proof}

\begin{lemma}\label{lem:available}
Every nonempty remainder in \eqref{eq:remainder}, with distinct
centered values, contains a selected pattern using three distinct value
classes. In particular, this pattern is bounded by \(r\).
\end{lemma}
\begin{proof}
Suppose every selected pattern has a repeated value or is pure. If a
repeated-value pattern occurs, choose a terminal vertex \(v\) of a
path in \cref{lem:paths}. Its row appears only as the single entry
of the last edge, say column \(j\). Thus
\(r_v=\lambda_j\in(0,1)\), contrary to integrality. If no
repeated-value pattern occurs, there is only the pure zero pattern. Its
single coefficient cannot have an integer sum while lying in \((0,1)\).
Hence a column with three distinct value classes occurs. Each of its
entries is at most one, so positive integrality of \(r\) makes it
available.
\end{proof}

\begin{lemma}\label{lem:small-remainder}
If the remainder in \eqref{eq:remainder} has \(h\le4\), it
contains at least \(\max\{0,h-2\}\) disjoint nonpositive-sum
triples. If \(h\le2\), all its items can be partitioned into
zero-sum triples.
\end{lemma}
\begin{proof}
For \(h=1\), the three remaining items already form a zero-sum
triple. For \(h=2\), take the available zero-sum triple from
\cref{lem:available}. Its three-item complement also has sum zero.
For \(h=3\), apply \cref{lem:average}. For \(h=4\), take
one available zero-sum triple and apply \cref{lem:average} to the
other nine items. The empty remainder needs no further packing.
\end{proof}

\section{Integrality for five fractional columns}\label{sec:integral}

The support bounds reduce the integral-packing problem for five patterns
to a six-value configuration. The next two lemmas settle that configuration
using only its zero-sum equations.

\begin{lemma}\label{lem:six-values}
On six distinct real values of total sum zero, the triples using three
distinct values and having sum zero form either an empty set or a single
pair of complementary triples.
\end{lemma}
\begin{proof}
The complement of any such triple is another such triple. By
\cref{lem:overlap}, two distinct triples intersect in at most one
value. A third triple could therefore contain at most one value from
each member of the complementary pair, leaving room for only two values.
\end{proof}

\begin{lemma}\label{lem:five-unit}
Let \(\beta\in\R^6\) have distinct coordinates and
\(\one^T\beta=0\). There is no matrix
\(P\in\Z_{\ge0}^{6\times5}\) of rank five, with column sums
three and \(\beta^TP=0\), such that
\begin{equation}\label{eq:five-unit}
 P\theta=\one_6,\qquad 0<\theta_j<1\quad(1\le j\le5).
\end{equation}
\end{lemma}
\begin{proof}
Summing rows in \eqref{eq:five-unit} gives \(\one^T\theta=2\).
The proof of \cref{lem:available} applies with \(\theta\) in place of
\(\lambda\), since the row totals \(P\theta=\one_6\) and the coefficient
sum are integral. Thus some selected column uses three distinct values. By \cref{lem:six-values}, at most two such columns
exist. If both were selected, their sum would be \(\one_6\).
The rank assumption would then make the unique solution of
\eqref{eq:five-unit} the vector having coefficients one on those two
columns and zero on the others. Thus exactly one selected column uses
three distinct values. Denote its triple by \(S\), and its
coefficient by \(\sigma\).

Let \(\eta\in\{0,1\}\) indicate whether a pure zero column is
selected. The other \(4-\eta\) columns are repeated-value
patterns. Their directed graph is a union of paths by
\cref{lem:paths}. Every nonzero value lies on one of these paths.
Indeed, a nonzero row outside the paths would appear only in \(S\),
forcing \(\sigma=1\). A zero row, if present, cannot lie on a
repeated-value path. It must have a pure column, since otherwise the same
argument would force \(\sigma=1\). Consequently the paths cover
exactly \(6-\eta\) vertices and have \(4-\eta\) edges, so
there are exactly two paths. Each terminal vertex belongs to \(S\),
because otherwise its row equation would force the coefficient of its
last edge to be one.

Along a path starting at a value \(b\), the values are
\(b,-2b,4b,\ldots\). The starts of both paths are nonzero. We
now consider their possible lengths.

Suppose \(\eta=0\). The lengths are either \((2,2)\) or
\((1,3)\). For lengths \((2,2)\), the values are
\[
 a,-2a,4a,\qquad b,-2b,4b.
\]
Their total sum gives \(b=-a\). The two terminal values in
\(S\) therefore sum to zero. Its third value would have to be
zero, although all six path values are nonzero.

For lengths \((1,3)\), write the values as
\[
 a,-2a,\qquad b,-2b,4b,-8b.
\]
The total sum gives \(a=-5b\). The terminal values \(-2a\)
and \(-8b\) sum to \(2b\), so
\(S=\{-2a,-8b,-2b\}\). Let \(u\) be the coefficient of
the short-path column, and let \(v,w,z\) be the successive
coefficients on the long path. The rows for \(a,-2a,b,-2b\)
give
\[
 2u=1,\qquad u+\sigma=1,\qquad
 2v=1,\qquad v+2w+\sigma=1.
\]
Hence \(u=v=\sigma=1/2\) and \(w=0\), contrary to
\eqref{eq:five-unit}.

Finally, suppose \(\eta=1\). The path lengths are \((1,2)\),
and the six values are
\[
 0,\qquad a,-2a,\qquad b,-2b,4b.
\]
Their total sum gives \(a=3b\). The terminal values sum to
\(-2b\), so the third value of \(S\) must be \(2b\).
The remaining values are \(0,3b,b,-2b\), none of which equals
\(2b\), since \(b\ne0\). This exhausts the possibilities.
\end{proof}

\begin{proof}[Proof of the first assertion of \cref{thm:main}]
Form the remainder of a representation attaining \(\rho(I)\le5\). An all-zero remainder
can be partitioned directly. Otherwise \eqref{eq:window} gives
\(3h\le2k-1\le9\), so \(h\le3\). The cases \(h\le2\)
have integral packings by \cref{lem:small-remainder}.

If \(h=3\), the same bounds force \(k=5\) and \(t=6\).
The positive integer vector \(\kappa\) has coordinate sum
\(3(k-h)=6\), hence \(\kappa=\one_6\). It follows that
\(\one^T\beta=0\) and
\(P\mu=\one_6\) with \(0<\mu<1\), contrary to
\cref{lem:five-unit}. Therefore \(h=3\) cannot occur. The
integral remainder packing, together with the triples removed initially,
uses exactly \(m\) zero-sum triples. The volume lower bound gives
\(\OPT(I)=m\). If \(\dim\Pcal_I\le4\), then \(\rho\le5\) by \cref{lem:sparse}.
\end{proof}

\section{The additive-one bound for eleven fractional columns}\label{sec:ten}

\subsection{A finite family of matrix statements}

For integers \(5\le h<k\), let \(\Acal_{k,h}\) consist of the
pairs \((P,\kappa)\) with the following properties. The matrix
\(P\in\Z_{\ge0}^{t\times k}\) has column sums three and rank
\(k\). The vectors \(\kappa\) and \(r=P\one-\kappa\) are
strictly positive and integral. There is a solution
\[
 P\mu=\kappa,\qquad 0<\mu_j<1,\qquad
 \one^T\mu=k-h.
\]
The space \(\ker P^T\) contains a vector with distinct coordinates.
Finally, every \((h-3)\)-subset \(J\) of columns satisfies
\(\sum_{j\in J}p_j\not\le r\). Write \(\Excl(k,h)\) for
the assertion \(\Acal_{k,h}=\varnothing\).

\begin{proposition}\label{prop:finite-reduction}
For the additive-one bound under \(\rho(I)\le11\), it suffices to
prove \(\Excl(k,h)\) for
\begin{equation}\label{eq:seven}
 (k,h)\in\{(8,5),(9,5),(10,5),(10,6),(11,5),(11,6),(11,7)\}.
\end{equation}
\end{proposition}
\begin{proof}
Choose a representation attaining \(\rho(I)\) and form \eqref{eq:remainder}. The cases \(h\le4\) are
settled by \cref{lem:small-remainder}. If \(h\ge5\),
\eqref{eq:window} and \(k\le11\) give exactly
\eqref{eq:seven}. The corresponding exclusion supplies
\eqref{eq:containment}, which gives \(h-2\) nonpositive-sum
triples as above.
\end{proof}

\subsection{Rows supported on one column}

Call a row \emph{private} if it is positive in exactly one column. Its
positive entry and its two multiplicities obey
\begin{equation}\label{eq:private}
 (\kappa_u,r_u;p_{uj})\in
 \{(1,1;2),(1,2;3),(2,1;3)\}.
\end{equation}
Indeed, \(p_{uj}\mu_j=\kappa_u\) and
\(p_{uj}(1-\mu_j)=r_u\) are positive integers whose sum is at
most three. Let \(a\) be the number of private rows of the first
kind, and let \(p_1,p_2\) count the other two kinds. Then
\(p_1+p_2\le1\). These \(c=a+p_1+p_2\) rows lie in
\(c\) distinct columns, each unavailable in the remainder.

A private double column has one additional entry, in a nonprivate row.
We call it the attachment row of that column. By
\cref{lem:paths}, these \(a\) attachment rows are distinct.
Consequently,
\begin{equation}\label{eq:private-count}
 c+a\le t.
\end{equation}
Only subsets of the other \(k-c\) columns need to be considered in
the noncontainment condition defining \(\Acal_{k,h}\).

\subsection{An extremal inequality for unit complementary multiplicities}

For \(q\ge1\), set
\begin{equation}\label{eq:turan-number}
 \tau_q(N)=\sum_{i=1}^q\binom{N_i}{2},\qquad
 \sum_iN_i=N,\quad |N_i-N_j|\le1.
\end{equation}
The complementary form of Tur\'an's theorem \cite{Turan1941} states
that a graph on
\(N\) vertices with independence number at most \(q\) has at
least \(\tau_q(N)\) edges. Equality holds precisely for a union
of \(q\) complete graphs whose orders differ by at most one. Empty
parts are permitted. We use both the inequality and its equality case.

\begin{lemma}\label{lem:unit-bound}
Suppose \((P,\kappa)\in\Acal_{k,h}\) and
\(\kappa=\one\). Let \(a\) count the private double columns,
let \(p\in\{0,1\}\) count the private pure column, and put
\(c=a+p\). Then
\begin{equation}\label{eq:unit-bound}
 t\ge 2c-p+\tau_{h-4}(k-c).
\end{equation}
\end{lemma}
\begin{proof}
Since \(r_u=\sum_jp_{uj}-1\), a row violates
\(\sum_{j\in J}p_j\le r\) exactly when its entire support is
contained in \(J\). Restrict attention to subsets of the \(k-c\)
nonprivate columns. The private rows and the \(a\) attachment rows
cannot give such a violation. Any remaining row whose support lies in these
columns has support size at least two. Choose a pair of columns in each of
these supports and form a simple graph on the \(k-c\) columns.

An independent set of size \(h-3\) contains no chosen pair and hence
no complete row support. It would therefore satisfy all capacity
inequalities, a contradiction. The graph has independence number at most
\(h-4\) and at most \(t-c-a\) edges. The extremal bound gives
\(t\ge c+a+\tau_{h-4}(k-c)\), as claimed.
\end{proof}

For example, \(k=10,h=6,t=12\) forces
\(\kappa=\one\). The minimum of the right-hand side of
\eqref{eq:unit-bound}, over the allowed integers \(c,p\), is
thirteen. Thus this case is excluded directly.

\subsection{Eleven columns with remainder size twenty-one}

\begin{proposition}\label{prop:eleven-seven}
The assertion \(\Excl(11,7)\) holds.
\end{proposition}
\begin{proof}
Suppose \((P,\kappa)\in\Acal_{11,7}\). The bounds
\eqref{eq:window} imply \(t=12\) and \(\kappa=\one\).
Substitution in \eqref{eq:unit-bound} leaves the four rows of
\cref{tab:extremal}. Each attains equality.

\begin{table}[ht]
\centering
\caption{The equality possibilities for \(k=11,h=7\).}
\label{tab:extremal}
\begin{tabular}{ccccc}
\toprule
\(p\)&\(a\)&\(k-c\)&Graph on nonprivate columns&Edges\\
\midrule
1&1&9&\(K_3\sqcup K_3\sqcup K_3\)&9\\
1&2&8&\(K_3\sqcup K_3\sqcup K_2\)&7\\
1&3&7&\(K_3\sqcup K_2\sqcup K_2\)&5\\
1&4&6&\(K_2\sqcup K_2\sqcup K_2\)&3\\
\bottomrule
\end{tabular}
\end{table}

For completeness, when \(p=0\) the expression
\(2c+\tau_3(11-c)\) is at least thirteen. When \(p=1\),
the inequality \(2c-1+\tau_3(11-c)\le12\) holds exactly for
\(c=2,3,4,5\), with equality in each case.

Equality in \cref{lem:unit-bound} means that all rows other than
private and attachment rows contribute distinct edges of the displayed
extremal graph. Each such row has support exactly two. To see this last
claim, suppose a row also contains a third column. Replace its chosen edge
by another pair from that support. If the third column belongs to the same
complete component, the replacement duplicates an existing edge and reduces
the number of distinct edges below the extremal value. If it belongs to
a different component, remove the original edge \(xy\) and use an
edge \(xz\) between components. Choose \(x,y\), one vertex
from the component of \(z\) other than \(z\), and one from
the third component. These form an independent set of size four. Both
possibilities contradict the construction in \cref{lem:unit-bound}.

Every private double column has coefficient \(1/2\). Its attachment
row has right-hand side one, so the other columns contribute exactly
\(1/2\) there. Hence
\begin{equation}\label{eq:half-bound}
 \mu_j\le\tfrac12
 \quad\text{for every nonprivate column meeting an attachment row.}
\end{equation}

Consider a component \(K_2\). Each of its two columns meets one
graph row. Since the sole pure column is private, each must also use
an attachment row to complete its column sum.
If its entry in the graph row were two, its remaining single entry would
be in an attachment row. This would give two repeated-value columns with
the same terminal row, contradicting \cref{lem:paths}. Both entries
in the graph row are therefore one. Its equation is
\(\mu_i+\mu_j=1\), so \eqref{eq:half-bound} forces both
coefficients to be \(1/2\).

In a component \(K_3\), each column meets two graph rows. Either
it has entry one in each and a third entry in an attachment row, or it has
entries two and one in the graph rows and no other entry. In the latter
case it defines a directed edge between those two graph rows. If all three
columns have this form, the degree restrictions in \cref{lem:paths}
force a directed cycle. If exactly one column has this form, the three row
equations can be written
\[
 x+y=1,\qquad x+2z=1,\qquad y+z=1.
\]
Their solution is \((x,y,z)=(1/3,2/3,1/3)\). The coefficient
\(y\) belongs to a column meeting an attachment row and contradicts
\eqref{eq:half-bound}. If exactly two columns have repeated entries,
the corresponding edges form a directed path. The equations become
\[
 a'+2b'=1,\qquad b'+2c'=1,\qquad a'+c'=1,
\]
with solution \((a',b',c')=(3/5,1/5,2/5)\). The first column
meets an attachment row, again contradicting \eqref{eq:half-bound}.
Thus every graph-row entry is one, and all three coefficients are
\(1/2\).

It follows that all ten nonpure columns have coefficient \(1/2\).
The pure column has coefficient \(1/3\). Their sum is
\(5+1/3=16/3\), whereas \(\one^T\mu=11-7=4\).
This contradiction proves the assertion.
\end{proof}

\subsection{The finite exclusions and the main theorem}

\begin{proposition}\label{prop:enumeration}
All seven assertions in \eqref{eq:seven} hold.
\end{proposition}
\begin{proof}
For each pair \((k,h)\), enumerate all lengths in
\eqref{eq:window}, all positive integer vectors \(\kappa,r\)
with the specified sums, and all nonnegative integer matrices with the
required column and row sums. The private-row description
\eqref{eq:private}, the intersection restriction
\eqref{eq:overlap}, and the directed-path restriction reduce this
finite enumeration. \Cref{app:enumeration} proves that the row and
column orderings retain a representative of every possible system and
justifies the further pruning rules.

Every matrix reaching the terminal calculation is excluded by an integer
identity proving inconsistency, deficient column rank, or a uniquely
forced coefficient outside \((0,1)\). The complete counts appear
in \cref{tab:enumeration}. The data contain the identity for each
terminal matrix. Independent integer arithmetic checks these identities.
A second enumeration of the initial row data checks the range of the
completed calculations. No terminal matrix survives.

The last row of parameter values also has the direct proof in
\cref{prop:eleven-seven}.
\end{proof}

\begin{proof}[Proof of the second assertion of \cref{thm:main}]
By \cref{prop:finite-reduction,prop:enumeration}, every remainder
of a representation attaining \(\rho(I)\le11\) contains at least
\(h-2\) nonpositive-sum triples when \(h\ge2\). Together
with the \(m-h\) triples removed initially, these give at least
\(m-2\) triples. The cases \(h=0,1\) are immediate from the
already removed triples. Apply \cref{prop:exact}.
\end{proof}

To bound the dimension, let \(b=\dim_{\Q}\operatorname{span}_{\Q}\{\beta_1,\ldots,\beta_t\}\).
Express the values in a rational basis of their span to obtain a
\(b\times t\) rational matrix of rank \(b\). Its kernel contains every
full pattern, since pattern entries are integers. The row \(\one^T\)
is independent of its rows because it takes value three on a full
pattern. Hence
\[
                    \rho(I)\le d(I)+1\le t-b.
\]
If any centered value is nonzero, this gives integrality for \(t\le6\)
and the additive-one bound for \(t\le12\). If all are zero the
instance is integral directly.

\section{Matching bounds for zero-sum triples}\label{sec:small}

\subsection{A sharp additive correction}

The next argument uses the number of items alone. For general
three-uniform hypergraphs F\"uredi's theorem gives
\(\nu^*\le 7\nu/3\), with the stronger bound \(2\nu\) in the
absence of a Fano plane \cite[p.~157]{Furedi1981}. Here all triples of
sum zero must be present. This closure condition lets us exclude equality
at \(2\nu\), even when some values are zero.

\begin{lemma}\label{lem:heavy}
Let \(H=H_0(a)\) on a finite set of labels, and take an extreme
optimum fractional matching \(x\) of positive weight. Either some edge
has weight at least \(1/2\), or every label used by \(x\) has
value zero and fractional degree one.
\end{lemma}
\begin{proof}
Write \(E^+\) for the support of \(x\) and \(T\) for the vertices
of fractional degree one. The incidence matrix on rows \(T\) and
columns \(E^+\) has full column rank. Otherwise a small perturbation
in either direction along a column dependence preserves all tight
equations, positivity on the support and the slack inequalities, contrary
to extremality. If all weights are below \(1/2\), each tight vertex
meets at least three support edges. Hence
\[
 3|T|\le\sum_{e\in E^+}|e\cap T|\le3|E^+|\le3|T|.
\]
Thus all used vertices are tight and the matrix is square and invertible.
Its transpose annihilates the vector of values on \(T\), so that vector
is zero.
\end{proof}

\begin{lemma}\label{lem:intersect}
If \(H_0(a)\) has a fractional matching of weight at least two, it
contains two disjoint edges.
\end{lemma}
\begin{proof}
Suppose all its edges intersect pairwise. Let \(x\) be an extreme
optimum of weight \(w\ge2\), and write \(d_x(v)\) for the fractional
degree of \(v\). The second alternative in \cref{lem:heavy} would
give at least six zero labels and hence two disjoint edges. Take
\(e=\{a,b,c\}\) of weight at least \(1/2\), using letters for
labels and writing \(\beta_v\) for their values. Then
\[
 3\ge\sum_{v\in e}d_x(v)
   =\sum_f |e\cap f|x_f\ge w+2x_e\ge3.
\]
Thus \(x_e=1/2\), \(w=2\), all three labels are tight and every
other support edge meets \(e\) in exactly one label.

Deleting the common label with \(e\) gives three families of exterior
pairs \(A,B,C\), indexed by \(a,b,c\), respectively. Each carries
weight \(1/2\). Pairs in different families intersect. If all the pairs
intersect, they have a common vertex or lie in a triangle. Indeed, a
pair avoiding the common vertex of two intersecting distinct pairs must
join their other endpoints. A common vertex would have load \(3/2\).
In a triangle all three exterior vertices are tight, since their total
load is three. The weighted sum of the edge equations gives
\(\sum_v d_x(v)\beta_v=0\). Subtracting the sum on \(e\) shows that
the exterior triangle itself is a zero-sum triple.

Otherwise, say \(A\) contains disjoint pairs \(pq,rs\). All pairs in
\(B\cup C\) join \(\{p,q\}\) to \(\{r,s\}\). If they intersect
pairwise, they have a common endpoint since the graph is bipartite.
It receives weight one from \(B\cup C\) and positive weight from \(A\),
which is impossible. Thus, after exchanging \(B,C\) and renaming
endpoints, \(B\) contains \(pr,qs\). A pair in \(C\) must be \(ps\)
or \(qr\), say \(ps\) by symmetry. The equal pair sums within \(A\)
and within \(B\) give
\[
 \beta_p=\beta_s=u,\qquad \beta_q=\beta_r=v,\qquad
 \beta_a=\beta_b=-(u+v).
\]
Now \(\beta_c=2(u+v)\) and \(\beta_c+2u=0\), whence \(2u+v=0\).
The triple \(psq\) is disjoint from \(e\) and has sum zero, the
last contradiction.
\end{proof}

For an intersecting family the strict inequality leaves at most five
tight rows. A small determinant bound turns this into an exact numerical
saving.

\begin{lemma}\label{lem:det}
A square zero-one matrix of order at most five has absolute determinant at most five.
\end{lemma}
\begin{proof}
Pad the matrix by an identity block to obtain a matrix \(A\) of order
five. Border the block \(\one\one^T-2A\) on the top and left with
ones to obtain a sign matrix \(H\) of order six. Subtracting its
first row from every other row gives
\(|\det H|=32|\det A|\).
Three rows have the same parity of the number of negative entries.
Their pairwise Hamming distances are even, so their inner products
have magnitude at least two. An inner product of magnitude six makes the rows dependent.
Otherwise all three magnitudes equal two, and the Gram determinant
is at most \(6^3-3\cdot6\cdot 2^2+2\cdot2^3=160\).
Orthogonalizing these rows first yields
\(|\det H|^2\le160\cdot6^3<192^2\). Thus \(|\det A|<6\).
\end{proof}

\begin{theorem}\label{thm:strict}
For every finite real assignment with at least one zero-sum triple,
\[
            \nu^*(H_0(a))\le2\nu(H_0(a))-\tfrac15 .
\]
The subtractive constant \(1/5\) is best possible.
\end{theorem}
\begin{proof}
Write \(w=\nu^*(H_0(a))\) and \(\nu=\nu(H_0(a))\).
If \(\nu=1\), then \(w<2\) by \cref{lem:intersect}. For an
extreme optimum, the number of tight labels is at most
\(\lfloor3w\rfloor\le5\). As in \cref{lem:heavy}, the positive
weights are determined by independent tight equations. Cramer's rule
and \cref{lem:det} give a common denominator at most five. Therefore
\(w\le9/5\).

Induct on the number of labels for \(\nu\ge2\). In the second
alternative of \cref{lem:heavy} the \(N\ge3\) used labels give
\(w=N/3\le2\lfloor N/3\rfloor-1/3\le2\nu-1/3\).
Otherwise delete the three labels of an edge \(e\) of weight at least
\(1/2\). The three degrees count \(e\) three times, so the weight lost is at most \(3-2x_e\le2\).
The remaining hypergraph contains all zero-sum triples on its labels
and has matching number at most \(\nu-1\). If it has an edge,
induction bounds the remaining weight by \(2(\nu-1)-1/5\). If it
has none, \(w\le2\).

For equality, give labels \(a,b,c,d,e,u,v\) the respective values
\((10,-11,1,1,-2,-8,13)\). The full list of zero-sum triples is
\(abc,abd,aeu,bev,cde\), as one checks by pairing values with the
negative of their sum. These five edges intersect pairwise and admit
weights \((2,2,1,1,3)/5\), of total weight \(9/5\).
\end{proof}

\begin{corollary}\label{thm:small}
Under \eqref{eq:class},
\[
 \nu_0\ge\lfloor m/2\rfloor+1,\qquad
 \nu_{\le0}\ge\min\{m,\lfloor m/2\rfloor+2\},\qquad
 \OPT-m\le\left\lfloor\frac{m-1}{4}\right\rfloor .
\]
In particular, \(m\le4\) implies integrality and \(m\le8\) implies
the additive-one bound.
\end{corollary}
\begin{proof}
The fractional matching number is \(m\), so \cref{thm:strict} gives
the first inequality. If a maximum zero-sum matching leaves items,
they have total centered value zero and include a feasible triple by
\cref{lem:average}. Substitution in \eqref{eq:exact} gives the last
inequality, since
\(\lceil(\lceil m/2\rceil-2)/2\rceil=\lfloor(m-1)/4\rfloor\).
\end{proof}

\subsection{Half-integral representations}

When all coefficients are multiples of \(1/2\), the number of
nonintegral coefficients gives a second bound that is sharp for the
zero-sum matching. The role of availability can be seen directly in
a graph on pattern copies.

\begin{theorem}\label{thm:half}
Suppose a representation \eqref{eq:representation} is half-integral
and has \(k\) nonintegral coefficients. Its floor remainder contains
at least \(\lceil k/6\rceil\) disjoint zero-sum triples. Moreover,
\[
             \nu_0\ge m-\left\lfloor\frac{\min\{k,m\}}{3}\right\rfloor,
       \qquad \OPT-m\le\left\lfloor\frac{\min\{k,m\}}{6}\right\rfloor.
\]
\end{theorem}
\begin{proof}
First take \(2y_p\) vertices of pattern \(p\), each with three
positions. At type \(u\), read its \(2n_u\) positions in vertex
order and assign them the cyclic list of its \(n_u\) labels twice.
The positions of a vertex are consecutive within this list, and
\(p_u\le n_u\), so no vertex repeats a label. Join the two occurrences
of each label. This gives a loopless cubic multigraph on \(2m\)
vertices. Independent vertices yield disjoint zero-sum triples.

After merging parallel edges, every component except \(K_4\) is
three-colorable by Brooks' theorem \cite{Brooks1941} or by greedy
coloring for maximum degree at most two. Thus at least a third of its
vertices can be taken. A \(K_4\) component uses six distinct labels,
whose values sum to zero by adding its four triple equations and
dividing by two. Any one triple and its complement give two disjoint
zero-sum triples. Hence \(\nu_0\ge\lceil 2m/3\rceil\).

The \(k\) fractional columns are distinct, and \(k\) is even since
\(k/2=m-\sum_p\lfloor y_p\rfloor\). Apply the same cyclic assignment
to these columns, one vertex per column, using the \(r_u\) remaining labels twice.
Loops may occur because a column need no longer fit. Each loop vertex
has just one external position. Two loop vertices cannot be adjacent.
Indeed, for columns \(2e_u+e_v\) a common external type \(v\)
determines \(u\) uniquely, and a pure zero column cannot share its
external type with a double column by \cref{lem:paths}.

Delete the \(a\) loop vertices and merge parallel edges. In the
resulting simple graph on \(N=k-a\) vertices,
\(\sum_v(3-\deg v)\ge a\), since all \(a\) external edges were
lost from surviving vertices. In a uniform random order, take each
vertex that precedes all its neighbors. This independent set has
expected size
\[
 \sum_v\frac1{1+\deg v}\ \ge\
 \sum_v\frac{4-\deg v}{6}\ \ge\ \frac{N+a}{6}=\frac{k}{6},
\]
where the first inequality holds for degrees zero through three.
The resulting triples together with the \(m-k/2\) floor triples give
\(\nu_0\ge m-\lfloor k/3\rfloor\). Put \(z=\min\{k,m\}\).
The two bounds give \(m-\nu_0\le\lfloor z/3\rfloor\).
If any items remain, \cref{lem:average} supplies one more feasible
triple. Thus \eqref{eq:exact} bounds the gap by
\(\lceil(\lfloor z/3\rfloor-1)/2\rceil=\lfloor z/6\rfloor\),
which also covers a perfect matching.
\end{proof}

\section{Finite witnesses for every fixed cardinality}\label{sec:finite}

Fix \(R\ge3\). Write \(\mathcal B_R\) for the instances with
\begin{equation}\label{eq:class-R}
 |V|=Rm,\qquad \frac{1}{R+1}<s_v<\frac{1}{R-1},\qquad
 \sum_v s_v=\LP(I)=m\in\Z_{>0}.
\end{equation}
Center sizes at \(1/R\). Use \(\Zcal_I,\Pcal_I,\rho(I)\) as in
the introduction with column sum \(R\), and write \(d(I)=\dim\Pcal_I\).
The arguments of \cref{lem:tight,lem:compression} apply with
\(R\) in place of three. Every \((R-1)\)-set fits and no
\((R+1)\)-set fits. If \(\nu_R\) is the maximum number of disjoint
feasible \(R\)-sets, then
\begin{equation}\label{eq:count-R}
 g(I):=\OPT(I)-\LP(I)=
 \left\lceil\frac{m-\nu_R}{R-1}\right\rceil.
\end{equation}
Indeed, after packing \(j\) such sets, the other \(R(m-j)\) items
can be packed in groups of at most \(R-1\). This is optimal among
packings with exactly \(j\) bins of cardinality \(R\), and the cost
is nonincreasing in \(j\).

\subsection{Restoring missing copies}

The floor remainder in \eqref{eq:remainder} can lose every copy of a
particular full pattern while its coefficient is still positive. We
now restore whole bins until each fractional pattern fits individually.
The number restored depends only on the fractional columns, even
if the original representation has many integral columns.

\begin{lemma}\label{lem:retain}
Let \(n\) be a positive integral multiplicity vector represented by
nonnegative weights \(\alpha_p\) on a finite family of available
nonnegative integer patterns \(p\le n\) with \(\one^Tp=R\). Suppose
\(m=\sum_p\alpha_p\) is integral. Let \(F\) consist of the \(k>0\)
patterns with nonintegral weights and put
\[
 f_p=\alpha_p-\lfloor\alpha_p\rfloor,\quad
 r=\sum_{p\in F} f_p p,\quad h=\sum_{p\in F} f_p,\quad
 D=\sum_u\left(\max_{p\in F}p_u-r_u\right)_+ .
\]
One can remove an integral collection of the given patterns so that
the remaining multiplicities \(n'\) have a representation by patterns
available in \(n'\), with the same fractional parts and total weight
\(m'\le h+D\le Rk-1\).
\end{lemma}
\begin{proof}
First remove all \(\lfloor\alpha_p\rfloor\) copies. The residual
vector \(r\) and \(h\) are integers. While a row \(u\) is deficient,
restore a removed copy using \(u\). Such a copy exists since the
original count was at least \(\max_{p\in F}p_u\). Each step reduces
the total deficit by at least one. Every restored pattern fits by virtue
of its own restored copy. The final representation consists of these
copies together with the original fractions, and every pattern in
it is available. Since \(r_u\ge1\) on every used row,
\[
 D\le\sum_{p\in F}\sum_{u:p_u>0}(p_u-1)\le (R-1)k.
\]
Now \(1\le h\le k-1\), proving the claim.
\end{proof}

The lemma makes no assumption on the scores defining allowed patterns.
For example, it also applies to a prescribed family of allowed
\(R\)-sets specified by type counts. In the scalar zero-sum case
there is a better estimate, especially for triples.

\begin{theorem}\label{prop:subinstance}
Every \(I\in\mathcal B_R\) with \(k=\rho(I)>0\) has a subinstance
\(I'\in\mathcal B_R\) satisfying
\begin{equation}\label{eq:subinstance}
 \rho(I')=k,\qquad d(I')\le d(I),\qquad g(I')\ge g(I).
\end{equation}
Writing \(Rm'=|I'|\), one may take
\[
 m'\le
 \begin{cases}
 \lceil4k/3\rceil,&R=3,\\
 \lfloor (R-2+1/\lceil R/2\rceil)(k-1)+R-1+1/R\rfloor,&R\ge4 .
 \end{cases}
\]
For triples at most \(3k+2\) types are needed. If \(k=0\), a
single full bin satisfies \eqref{eq:subinstance}.
\end{theorem}
\begin{proof}
Apply \cref{lem:retain} to a representation attaining \(k\). Its
remaining patterns are full, so the retained volume is \(m'\), and
the representation gives a fractional perfect matching on the actual
labels. Embed the pattern vectors by inserting zeros on deleted rows.
Then \(\Pcal_{I'}\subseteq\Pcal_I\). The removed full bins extend any
packing of \(I'\) to one of \(I\), proving the gap inequality. They
also extend every fractional representation by adding only integers to
its coefficients. Hence \(\rho(I')\ge k\), while the construction
gives the reverse inequality. An integral representation when \(k=0\)
gives the asserted single bin.

For the general estimate, \(r_u\) is an integer at least
\(f_p p_u\) for each \(p\in F\). Charging a row deficit to one
maximizing column gives
\[
 h+D\le\sum_{p\in F}
 \left(f_p+R-\sum_u\lceil f_p p_u\rceil\right).
\]
If \(p\) has at least two occupied rows, then either its ceiling sum
is at least three or it has exactly two rows, both with ceiling one.
In the latter case \(f_p\le1/\lceil R/2\rceil\). Its contribution
is thus at most \(R-2+1/\lceil R/2\rceil\). A pure column contributes
at most \(R-1+1/R\), by separating \(f_p\le1/R\) from \(f_p>1/R\).
Only the zero type permits such a column.

For triples consider the edges \(u\to v\) of the fractional patterns
\(2e_u+e_v\) for which \(r_u=1\). Write \(a\) for their number.
Let \(b=(3-r_{u_0})_+\) if a fractional pure column occurs at the
zero type \(u_0\), and \(b=0\) otherwise. Then \(D=a+b\).
By \cref{lem:paths} these edges form vertex-disjoint paths away from
the zero type. On a path of length \(\ell\), the complement
\(\kappa=\sum_{p\in F}(1-f_p)p\) is at least one at the endpoints
and at least two at each interior vertex. Indeed an interior row has
column total at least three and \(r_u=1\). The path thus contributes
at least \(2\ell\). The pure row contributes at least \(b\), so
\[
            3(k-h)\ge2a+b,\qquad
            m'\le h+a+b\le k+(a+2b)/3 .
\]
By \cref{lem:available} there is a column on three distinct values.
Without a pure column \(a\le k-1\). With one, \(a\le k-2\) and
\(b\le2\). Taking integer parts gives \(m'\le\lceil4k/3\rceil\).
Each restoration uses a deficient original row and introduces at most
two new types. Consequently their total number is at most
\(3h+2(a+b)\le3k+b\).
\end{proof}

\subsection{Preserving signs by small integers}

\begin{lemma}\label{lem:integer-values}
Let \(R\ge3\) be an integer, and let \(\beta\in\R^t\) have distinct
coordinates. There is a vector \(w\in\Z^t\) with distinct
coordinates such that
\begin{equation}\label{eq:signs}
 \sgn(p^Tw)=\sgn(p^T\beta)
 \quad\text{whenever }p\in\Z_{\ge0}^t,\ \one^Tp=R,
 \qquad \|w\|_\infty\le tR^{t-1}.
\end{equation}
The order of all coordinates is preserved as well.
\end{lemma}
\begin{proof}
Consider the finitely many linear forms \(p^Tx\) with
\(\one^Tp=R\), together with \((e_u-e_v)^Tx\) for \(u<v\).
For a form that vanishes at \(\beta\), impose equality to zero.
For a positive form impose \(L(x)\ge1\), and for a negative form
impose \(-L(x)\ge1\). A sufficiently large positive multiple of
\(\beta\) satisfies this system, so its polyhedron \(S\) is
nonempty.

The forms \(Re_u^Tx\) restrict each coordinate to the sign of
\(\beta_u\), or fix it to zero. Hence
\(f(x)=\sum_u\sgn(\beta_u)x_u\) equals \(\sum_u|x_u|\)
on \(S\). For any \(x_0\in S\), the sublevel set
\(\{x\in S:f(x)\le f(x_0)\}\) is closed and bounded.
Thus \(f\) attains its minimum and the minimizing face is compact. An extreme point
of that face is a vertex of \(S\).

Choose \(t\) independent active equations at a vertex and write
them as \(Bx=b\). The rows of the integer matrix \(B\) have
Euclidean norm at most \(R\), and each coordinate of \(b\)
is zero or one. By Cramer's rule,
\(w=|\det B|x\) is an integer vector. Expanding the determinant
with one column replaced by \(b\) expresses each \(w_u\), up
to sign, as a sum of at most \(t\) minors of order \(t-1\).
Hadamard's determinant inequality bounds each minor by \(R^{t-1}\).
Thus \(|w_u|\le tR^{t-1}\). Positive scaling preserves all
imposed equalities and signs. The comparison forms preserve distinctness
and coordinate order.
\end{proof}

\subsection{Computing the largest gap}

The vertex argument has an algorithmic consequence. It is enough to
enumerate the defining equations of a vertex. Enumerating the entire
box of integer vectors in \eqref{eq:signs} would give a quadratic
exponent.

\begin{theorem}\label{thm:finite}
For integers \(s\ge1\) and \(R\ge3\), with \(R\) fixed, put
\[
 D_R(s)=\sup_{I\in\mathcal B_R,\ d(I)<s}g(I),\qquad
 F_R(s)=\sup_{I\in\mathcal B_R,\ \rho(I)\le s}g(I).
\]
Each supremum is a maximum over rational instances of \(O_R(s)\)
items and \(O_R(s^2)\) bits. Either value can be computed
deterministically in \(2^{O_R(s\log(s+1))}\) bit operations.
For \(R=3\), at most \(3\lceil4s/3\rceil\) items suffice.
\end{theorem}
\begin{proof}
The argument of \cref{lem:sparse} gives \(\rho(I)\le d(I)+1\)
for every \(R\). Thus either restriction gives \(k\le s\), and
\cref{prop:subinstance} preserves the relevant restriction.
It suffices to search up to the size bounds there, including \(m'=1\).
For each possible number \(t=O_R(s)\) of types, consider all
positive integer multiplicities summing to \(Rm^{\prime}\) and all nonsingular systems
\(Bx=b\) of order \(t\) drawn from
\[
 \begin{split}
 B_{i,\cdot}&\in
 \{p^T:p\in\Z_{\ge0}^t,\ \one^Tp=R\}
 \ \cup\ \{(e_u-e_v)^T:u<v\},\\
 b_i&\in\{-1,0,1\}.
 \end{split}
\]
Form \(w=|\det B|x\), discard repetitions of coordinates, and take
\[
              s_u=\frac1R+
              \frac{w_u}{R(R+1)\|w\|_\infty+1}.
\]
These sizes satisfy the strict bounds in \eqref{eq:class-R}.
By \cref{lem:integer-values} the list of systems realizes every
required sign pattern, including zeros. Indeed its active constraints,
after undoing any sign reversal, have exactly the displayed form.
Thus all full and feasible \(R\)-sets, their representation equations
and the optimum in \eqref{eq:count-R} are preserved. There are
\(O_R(t^R)\) row choices, giving \(2^{O_R(s\log(s+1))}\) systems
and multiplicity lists. The determinant bound uses \(O_R(t)\) bits per
coordinate.

List all full patterns bounded by the multiplicities. Test nonnegative
cone membership for \(n\) by rational linear programming. Discard
failures. Membership also certifies exact volume. For \(D_R\) the rank of the pattern matrix
minus one is the required dimension. For \(F_R\) enumerate at most
\(m'\) full patterns with repetition as the integral part and at most
\(s\) distinct full patterns as the fractional part. Subtract the
integral part and test whether the residual vector is represented by
the latter columns with coefficients in \([0,1]\). Endpoints only
reduce the nonintegral count. Availability is tested against \(n\)
before subtraction. There are \(2^{O_R(s\log(s+1))}\) choices.

Finally, on any nonempty label set \(U\) choose a fixed \(v\in U\)
and compute the largest feasible matching by
\[
 M(U)=\max\Bigl(\{M(U\setminus\{v\})\}\ \cup\
 \{1+M(U\setminus e):v\in e\subseteq U,\ |e|=R,\ s(e)\le1\}\Bigr),
\]
where \(M(\varnothing)=0\) and \(s(e)=\sum_{i\in e}s_i\).
There are \(2^{O_R(s)}\) states. All linear systems and individual
arithmetic operations use polynomial bit complexity. Every passing
instance belongs to the required class, and each original gap is
dominated by one of these candidates.
\end{proof}

In particular the logarithmic additive bound of Hoberg and Rothvo\ss\
\cite{HobergRothvoss2017} gives
\begin{equation}\label{eq:log-upper}
             D_R(s)\le F_R(s)=O_R(\log(s+1)).
\end{equation}
Indeed the retained instance has optimum at most its \(O_R(s)\)
item count. A configuration relaxation that allows extra copies of a
type has the same value here, since volume is a lower bound even for
that relaxation. The reduction bounds the largest gap over a class.
It does not assert equality of the original and retained integer gaps,
or require finding a sparsest fractional representation in polynomial
time.

\section{Sharp examples and the limit of containment}\label{sec:examples}

\subsection{The minimum number of sizes}

\begin{proposition}\label{prop:seven}
Seven is the minimum number of distinct sizes in an instance of
\eqref{eq:class} with a positive additive gap.
\end{proposition}
\begin{proof}
The lower bound follows from \cref{thm:main} and the dimension estimate
at the end of \cref{sec:ten}. For the converse take
\[
  \beta=(0,3,-6,1,-2,4,2)^T,\qquad n=(5,3,2,3,3,1,1)^T,
  \qquad s_u=\frac13+\frac{\beta_u}{100}.
\]
The admissible zero-sum triples, in unscaled values, are
\[
 \begin{array}{lll}
 (0,0,0),&(3,3,-6),&(1,1,-2),\\
 (-2,-2,4),&(0,-2,2),&(-6,4,2).
 \end{array}
\]
To check completeness, a single negative value requires a nonnegative
pair of sum six or two. Two negatives can be offset only by four,
and the only nonnegative zero triple is pure. Reading the triples from left to right across each row, the
coefficients are \(3/2,3/2,3/2,1/2,1/2,1/2\). They give the
displayed multiplicities and have sum six. The rows for values
\(3,1,-6,4,2,0\), in this order, determine all coefficients uniquely.
In particular the three copies of value \(3\) cannot be covered by
integral multiples of the only pattern using them. Thus \(d=5\),
\(\rho=6\), and \(\OPT=7\) by \cref{thm:main}.
\end{proof}

\begin{proof}[Proof of \cref{cor:exact-gaps}]
The upper bounds follow from \cref{thm:main} and \(\rho\le d+1\).
The example in \cref{prop:seven} attains gap one with \(d=5\) and
\(\rho=6\). Both suprema are nondecreasing in their respective
parameters.
\end{proof}

\subsection{An eighteen-item instance}

Consider the distinct centered values and multiplicities
\begin{equation}\label{eq:basic-values}
 \beta=(-34,-28,-20,7,10,13,14,17,21)^T,
 \qquad n=(2,2,2,1,3,1,3,3,1)^T.
\end{equation}
Their total multiplicity is eighteen and their weighted sum is zero.
Multiplying the values by \(1/1000\) and adding \(1/3\)
gives sizes in \((1/4,1/2)\). The complete zero-sum patterns are
\begin{equation}\label{eq:basic-patterns}
\begin{array}{ll}
 p_1=(-20,10,10),&p_2=(-20,7,13),\\
 p_3=(-28,14,14),&p_4=(-28,7,21),\\
 p_5=(-34,17,17),&p_6=(-34,13,21).
\end{array}
\end{equation}
Here a triple of values denotes its multiplicity vector in the row order
of \eqref{eq:basic-values}. Each zero-sum triple has one negative
and two positive values. Two negative values have sum at most \(-40\),
which the largest positive value cannot offset. The positive pairs with
sums twenty, twenty-eight, and thirty-four are exactly those listed in
\eqref{eq:basic-patterns}.

The pattern matrix is
\begin{equation}\label{eq:basic-matrix}
 A=\begin{pmatrix}
 0&0&0&0&1&1\\
 0&0&1&1&0&0\\
 1&1&0&0&0&0\\
 0&1&0&1&0&0\\
 2&0&0&0&0&0\\
 0&1&0&0&0&1\\
 0&0&2&0&0&0\\
 0&0&0&0&2&0\\
 0&0&0&1&0&1
 \end{pmatrix}.
\end{equation}
Its columns are independent. The rows for values ten, fourteen, and
seventeen first determine the coefficients of \(p_1,p_3,p_5\).
The three negative-value rows then determine the remaining coefficients.
Moreover,
\begin{equation}\label{eq:basic-coefficients}
 A\one=2\one,
 \qquad n=A\alpha,
 \qquad \alpha=(3/2,1/2,3/2,1/2,3/2,1/2)^T.
\end{equation}
Thus \(\LP=6\), and the complete pattern polytope is a
five-dimensional simplex with the displayed unique representation.

\begin{proposition}\label{prop:basic-example}
The instance \eqref{eq:basic-values} has
\[
 \nu_0=4,\qquad \nu_{\le0}=5,\qquad \OPT=7.
\]
\end{proposition}
\begin{proof}
On the labelled items of positive value, draw an edge for each pair that can occur
in a zero-sum triple. This graph is the disjoint union of four triangles:
one on the three copies of ten, one on the three copies of fourteen, one
on the three copies of seventeen, and one on the values seven, thirteen,
and twenty-one. Every zero-sum matching gives a matching in this graph,
so it has at most four edges. Taking \(p_1,p_3,p_5,p_2\)
realizes four disjoint zero-sum triples.

There are five disjoint nonpositive-sum triples
\begin{equation}\label{eq:five-triples}
 (-20,10,10),\quad(-20,7,13),\quad(-28,14,14),\quad
 (-28,10,14),\quad(-34,17,17).
\end{equation}
Their sums are \(0,0,0,-4,0\). A matching of six nonpositive-sum
triples would cover all items. Since the total sum is zero, every one of its
triples would be zero-sum, contradicting \(\nu_0=4\).
The optimum follows from \cref{prop:exact}.
\end{proof}

This example attains the gap bound of \cref{thm:small}.
It also distinguishes two kinds of integer remainder. Removing
\(\lfloor\alpha\rfloor=(1,0,1,0,1,0)^T\) leaves
\begin{equation}\label{eq:basic-remainder}
 r=\tfrac12A\one=\one_9.
\end{equation}
Only \(p_2,p_4,p_6\) are available, and these patterns pairwise
intersect. The items of values 10, 14, and 17 lie in no available
zero-sum triple. Thus this remainder has no zero-sum fractional perfect
matching. The retained-pattern construction of \cref{lem:retain}
keeps the capacities needed for a fractional perfect matching.

\subsection{Separating the scales}

For \(B\ge1\), take \(B\) copies of
\eqref{eq:basic-values}, and multiply the centered values of copy
\(j\) by \(C_j=100^j\), where \(0\le j<B\).
Set
\begin{equation}\label{eq:family-sizes}
 s_{j,u}=\frac13+\frac{C_j\beta_u}{1000C_{B-1}},
 \qquad n_{j,u}=n_u.
\end{equation}
These are rational sizes in \((1/4,1/2)\). Distinct copies have
distinct centered values, because their absolute-value intervals are
disjoint.

\begin{lemma}\label{lem:scales}
Every zero-sum triple in \eqref{eq:family-sizes} belongs to a
single copy.
\end{lemma}
\begin{proof}
Work with the unnormalized integer values \(C_j\beta_u\).
The basic values are nonzero integers of absolute value between seven and
thirty-four, and no pair of basic values has sum zero. Consider a triple
using more than one scale and let \(C\) be its largest scale.
If exactly one value has this scale, its absolute value is at least
\(7C\), while the other two have total absolute value at most
\(68C/100\). If two values have scale \(C\), their sum is a
nonzero integer multiple of \(C\), with absolute value at least
\(C\). The third value has absolute value at most \(34C/100\).
Neither case permits sum zero.
\end{proof}

\begin{proof}[Proof of \cref{thm:family-intro}]
By \cref{lem:scales}, the complete zero-sum pattern matrix is
\(P_B=\operatorname{diag}(A,\ldots,A)\). It has \(6B\)
independent columns, so its convex hull is a simplex of dimension
\(6B-1\). The fractional representations in
\eqref{eq:basic-coefficients} combine to give \(\LP(I_B)=6B\).
Zero-sum edges stay within copies, so
\(\nu_0(I_B)=4B\) by \cref{prop:basic-example}.

Choose the five triples in \eqref{eq:five-triples} in every copy.
They leave the three items
\((-34C_j,17C_j,21C_j)\). For \(1\le j<B\), add the
triple
\begin{equation}\label{eq:cross-triple}
 (-34C_j,17C_j,21C_{j-1}).
\end{equation}
These triples are pairwise disjoint and avoid the five triples already
chosen in every copy. Their sums are
\(-17C_j+21C_{j-1}<0\). We obtain
\(5B+(B-1)=6B-1\) nonpositive-sum triples. A matching of
\(6B\) such triples would have to be entirely zero-sum, since it
would cover every item of a zero-total assignment. This contradicts
\(\nu_0(I_B)=4B\). Thus \(\nu_{\le0}(I_B)=6B-1\),
and \(\OPT(I_B)=6B+1\) by \cref{prop:exact}.

The unique fractional representation has coefficients \(\alpha\)
in each copy, so \(\rho=6B\). Its integer remainder has multiplicity one in all \(9B\)
value classes. Within each copy only the three patterns on distinct values
\(p_2,p_4,p_6\) are available, and they pairwise intersect.
By \cref{lem:scales}, no additional zero-sum triple joins different
copies. Choosing one such triple in each copy gives a maximum zero-sum matching
of size \(B\) in the remainder.
\end{proof}

Both matching estimates in \cref{thm:half} are attained here:
the whole instance has \(4B\) disjoint zero-sum triples and the
remainder has \(B\).

\begin{corollary}\label{cor:negative-count}
In the instance \(I_B\), every matching of at least \(6B-2\)
nonpositive-sum triples contains at least \(2B-2\) triples of
strictly negative sum.
\end{corollary}
\begin{proof}
At most \(\nu_0(I_B)=4B\) of its triples can have sum zero.
\end{proof}

\subsection{The first failure of the selected-pattern condition}

\begin{proposition}\label{prop:obstruction}
For every \(B\ge2\), the assertion \(\Excl(6B,3B)\) is
false. In particular, \(\Excl(12,6)\) is false even when the
selected columns are all the vertices of the complete pattern polytope.
\end{proposition}
\begin{proof}
Use \(P_B\) and put
\[
 \mu=\tfrac12\one_{6B},\qquad \kappa=r=\one_{9B}.
\]
The column sums, rank, and positive integer conditions follow from
\cref{eq:basic-matrix,eq:basic-coefficients}. The scaled vector
\((C_j\beta_u)_{j,u}\) has distinct coordinates and lies in
\(\ker P_B^T\). Also \(\one^T\mu=3B=k-h\).
The remainder contains at most \(B\) disjoint zero-sum triples.
Since \(B<3B-3=h-3\) for \(B\ge2\), no required column
subset is accommodated. This gives a member of \(\Acal_{6B,3B}\).
\end{proof}

For \(B=2\), the original instance has thirty-six items, pattern
dimension eleven, fractional optimum twelve, and integer optimum thirteen.
Its eighteen-item remainder contains only two disjoint zero-sum triples,
whereas \eqref{eq:containment} would require three. Because the
complete zero-sum pattern polytope is already a simplex, adding further
zero-sum columns cannot change this conclusion. The strictly negative
triples in \cref{eq:five-triples,eq:cross-triple} supply the
additional packing flexibility.

\section{Completing the volume in polynomial size}\label{sec:questions}

Mehta \cite{Mehta2026} proved unboundedness in the exact-volume
three-item class. We want a quantitative reduction that also preserves
a perfect packing when one exists. Doron-Arad's construction
\cite[Lemma~2.1]{DoronArad2026} encodes partial bin loads by triples.
Its output has exact volume when the input has a fractional partition
into full bins and the target bin count equals the total weight of
this partition. We first produce such a partition
without making the number of items proportional to a common denominator.

\subsection{Two additional bins}

Call \(S\) a triple instance if it has \(3b\) labelled items of sizes
in \((1/4,1/2)\) with \(\LP(S)=b\), where \(b\ge1\) is integral.
We allow its volume to be less than \(b\). Counting items shows that
an optimum fractional solution is a fractional partition into feasible
triples. There are \(O(b^3)\) triples, so an exact basic solution with
at most \(3b\) positive weights can be found in polynomial time for
rational input.

\begin{lemma}\label{lem:dyadic}
Given a rational triple instance \(S\), one can in polynomial time
replace its sizes without changing its configurations and add \(O(b^2)\)
labelled items to form \(S^+\) with the following properties.
\begin{enumerate}
\item \(S^+\) has volume \(b+2\) and a fractional partition into
full bins.
\item Every packing of \(S\) into \(b\) bins extends, after the
replacement of sizes, to a packing of \(S^+\) into \(b+2\) bins.
\item Deleting the added items from any packing gives a packing of
\(S\) with at most the same number of bins.
\end{enumerate}
\end{lemma}
\begin{proof}
Put \(B=\max\{b,3\}\) and \(J=\lceil\log_2 B\rceil+1\).
We first arrange that the slack of every feasible triple is less than
\(2^{-J}\) and that all sizes are multiples of \(2^{-L}\) for
some \(L=O(b)\). Apply \cref{lem:integer-values} with \(R=3\) to the distinct
centered values, assigning each label the integer of its type.
There are polynomially many linear constraints,
and a vertex can be found by rational linear programming, for example
by minimizing the objective in the proof and then successively minimizing
the coordinates on the compact minimizing face. For \(H=\|w\|_\infty\),
use provisional sizes
\[
       \frac13+\frac{w_u}{48B(H+1)} .
\]
Every nonzero deviation of a triple sum from one has magnitude at
least \(1/(48B(H+1))\). Choose the least \(L>J\) with
\(3\cdot2^{-L}<1/(48B(H+1))\) and round all sizes down to multiples
of \(2^{-L}\). Since \(\log_2(H+1)=O(b)\), this has the required
length. The sizes stay inside the original interval. No infeasible
triple becomes feasible, and on feasible triples the slack is less
than \(1/(12B)<2^{-J}\). This proves the configuration claim and (iii).

A coin at level \(i\) is an added item of size \(2^{-i}\).
For each positive triple of a basic solution, fill its slack using the
binary expansion through level \(L\). This uses at most one coin at
each level \(J,\ldots,L\) and none at coarser levels. These full rows
have total weight \(b\). The weighted numbers of coins, however, need
not be integers.

Add two rows of weight one, each consisting of \(B\) coins at every
level \(J,\ldots,L\) and the binary expansion of the remaining volume
\[
                   1-B\sum_{i=J}^L 2^{-i}.
\]
This number is positive, less than one and a multiple of \(2^{-L}\).
In the first of these two rows mark one original coin at each level
\(J,\ldots,L-1\). Splitting a marked coin replaces it by two coins
one level finer and preserves the volume of the row.

Process the levels \(i=J,\ldots,L-1\) in order. Let \(T_i\) be
the current weighted number of level-\(i\) coins, including any created
at the preceding level. Split the marked coin on a fraction
\(f_i=T_i-\lfloor T_i\rfloor\) of the first added row. Formally,
parametrize that row by \(u\in[0,1)\) with unit density and split at
level \(i\) precisely for \(u<f_i\). Only the original marked coins
are split. The thresholds give at most \(L+1\) row variants and
leave \(N_i=\lfloor T_i\rfloor\) coins in weighted total at level \(i\).

Coarser levels \(i<J\) already have integral counts. The last count
\(N_L\) is integral as well. In units of \(2^{-L}\), the total
volume \(b+2\), the total volume of the original items and all coarser
coin contributions are integers. Moreover, for \(i\ge J\) we have
\(N_i\ge2B\). A row needs at most \(B+3\le2B\) coins of that level,
including binary change and two possible incoming coins. At \(i<J\)
the two added rows have identical counts, so each row also fits there.

Create \(N_i\) distinct labels at each level. For a row using \(k_i\) coins, we need each of the \(N_i>0\)
labels to occur with probability \(k_i/N_i\). Summing over the rows
then gives coverage one for each label. The following joint choice
realizes these marginal probabilities. For a common parameter \(v\in[0,1)\), take \(k_i\) consecutive labels modulo
\(N_i\), starting at \(\lfloor N_i v\rfloor\). The label breakpoints \(j/N_i\)
have denominators at most \(N_i=O(B)\), and there are
\(O(BL)=O(b^2)\) breakpoints in total. The splitting thresholds
\(f_i\) also have polynomial bit length. Their denominators divide
a common denominator of the basic solution, since each update uses
integer combinations and fractional parts. This proves (i).

Finally, any integral partition into \(b\) feasible triples uses at most
\(b\) coins at each level to fill the same binary slacks. The remaining
coins have total size two. Pack them in nonincreasing size order.
At each step the free space in each bin is an integer multiple of the
current coin size, so the two bins suffice. This proves (ii).
\end{proof}

\subsection{Encoding full bins by triples}

\begin{theorem}\label{thm:complete}
From a rational triple instance \(S\) one can construct in polynomial
time an instance \(I\) satisfying \eqref{eq:class} with \(m=O(b^2)\).
For every integer \(t\ge0\), a packing of \(I\) into \(m+t\) bins can be converted in polynomial
time into a packing of \(S\) into at most \(b+2+96t\) bins.
With \(m=O(b^3)\) one can additionally ensure that
\(\OPT(S)=b\) implies \(\OPT(I)=m\).
In both cases the sizes can be required to lie within any given
rational \(\varepsilon>0\) of \(1/3\).
\end{theorem}
\begin{proof}
We specify the states for \cite[Lemma~2.1]{DoronArad2026}. Its input
is a labelled instance \(S^+\), a target \(b'=b+2\) and a set \(V_*\)
of states with rational loads in \([0,1]\). A path traverses distinct
states, inserting a distinct item at each step and increasing the load
by at least that item's size. We use equality at every step. The
required fractional paths have weight \(b'\), cover each item to
weight one and use each state to weight at most one.

For each triple of positive weight in the basic solution take a private
sequence
of states at the successive prefix loads of the row completed with
coins, including loads zero and one. The weight is at most one because
the triple covers an original item. All choices of coin labels use the
same states. Each of the two added rows has its own sequence of prefix
loads. In the first, allow an extra midpoint state at each marked
position. A path visits this midpoint precisely when the coin is split,
so all variants rejoin at the end of the position. Their total weight
is one. Thus \cref{lem:dyadic} supplies the required paths using
\(O(bL+BL)=O(b^2)\) states. Counting states with their path weights gives
\[
 |V_*|\ \ge\ \sum_\pi x_\pi\bigl(|I(\pi)|+1\bigr)
              =|S^+|+b',
\]
where \(I(\pi)\) denotes the items traversed by path \(\pi\).

To preserve an integral packing without knowing its triples, we add
states indexed by ordered pairs and single labels. For an ordered
feasible triple \((i,j,k)\) of the resized items, first insert \(i,j\)
and reserve \(k\) for the end. Put \(x=s_i+s_j\) and \(y=1-s_k\).
Then \(0<x\le y<1\) and \(y-x<2^{-J}\). At levels \(0\le h\le L\)
provide the loads
\[
    x_h=2^{-h}\lceil2^h x\rceil\quad\text{indexed by }(i,j),
    \qquad
    y_h=2^{-h}\lfloor2^h y\rfloor\quad\text{indexed by }k.
\]
Use one state per distinct load within each index. The initial loads
\(0,s_i\) are private to the first label \(i\), and the final load
one is private to the last label \(k\), with distinct states for
these roles.

Let \(\ell\) be the smallest level whose grid meets \([x,y]\).
It exists since the sizes are multiples of \(2^{-L}\). Exactly one
grid point lies there, since two consecutive points would include one
from a coarser grid. Thus \(x_\ell=y_\ell\). Traverse
\[
         x=x_L,\ldots,x_\ell=y_\ell,\ldots,y_L=y ,
\]
omitting repeated loads and using the pair state at the meeting point.
Each positive step between levels \(h-1\) and \(h\) adds a coin of
size \(2^{-h}\). At most two coins per level are used, all with
\(h>J\). Now insert \(k\). Disjoint triples use disjoint indices,
and \(N_h\ge2B\) supplies enough distinct coins for all \(b\) triples.
These states cost \(O(b^2L)\).

The remaining coins still have total size two. Let \(K\) be
the total number of coins. For each of the two bins containing only
leftover coins provide a private copy of the load set
\[
 \{0\}\ \cup\
 \{1-u2^{-i}:1\le i\le L,\ 0\le u\le K,\ u\in\Z,\ u2^{-i}\le1\}.
\]
In the descending packing from \cref{lem:dyadic}, immediately after
a level-\(i\) coin the unused volume is a multiple of \(2^{-i}\) and
will be filled by at most \(K\) coins of size at most \(2^{-i}\).
Every prefix is therefore represented using \(O(KL)=O(b^3)\) states. The \(b'\) full bins yield
pairwise disjoint paths on the augmented state set. The additional
states may have zero fractional use.

For either state set the cited lemma gives \(3m\) items with
\(m=|V_*|+b'\), fractional optimum \(m\) and the stated size
restriction. Its integral-path assertion gives the perfect packing
in the augmented case. Its decoder yields at most \(b'+96t\) bins
for \(S^+\), from which we delete the coins.

It remains to check the volume of the output. In equations (2.3)--(2.7)
of \cite{DoronArad2026} the total type score is zero. The two load
scores for each state cancel. The source items contribute \(s(S^+)\),
the filler items contribute zero and the endpoints contribute \(-b'\).
For the positive rational scale \(\lambda\) in that construction,
\[
             s(I)=m+\frac{\lambda}{4}\bigl(s(S^+)-b'\bigr)=m.
\]
This final equality is where completion of the volume is used.
\end{proof}

\section{Changing the cardinality and transferring gaps}\label{sec:transfer}

\subsection{An exact lift}

The following construction preserves every full pattern and determines
exactly how much a packing can gain by using fewer original items in
some bins. Write \(\nu_R(I)\) as in \eqref{eq:count-R} and put
\(\delta_R(I)=m-\nu_R(I)\) on \(\mathcal B_R\).

\begin{theorem}\label{thm:lift}
For \(3\le q<R\) and \(I\in\mathcal B_q\) there is
\(I^\uparrow\in\mathcal B_R\) with the same \(m\), an affinely
isomorphic full-pattern polytope and the same coefficient polytope
in \eqref{eq:representation}. In particular \(d,\rho\) are unchanged.
Moreover
\begin{equation}\label{eq:lift}
 \delta_R(I^\uparrow)=
 \left\lceil\frac{\delta_q(I)}{R-q+1}\right\rceil,\qquad
 g(I^\uparrow)=
 \left\lceil\frac{\delta_q(I)}{(R-q+1)(R-1)}\right\rceil .
\end{equation}
For \(q=3\), write \(C_R=\binom{R-1}{2}\). Then
\(g(I^\uparrow)=\lceil g(I)/C_R\rceil\), and any packing into
\(m+t\) bins decodes to a packing of \(I\) into at most \(m+C_Rt\)
bins.
\end{theorem}
\begin{proof}
Give original item \(v\) the score \(R-q+a_v\), where
\(a_v=s_v-1/q\), and add \((R-q)m\) items of score \(-q\).
The total score is zero. Turn each score \(w\) into a size
\(1/R+\varepsilon w\), where \(0<\varepsilon\le1/(R^2(R+1))\).
All scores have magnitude less than \(R\). An \(R\)-set with
\(\ell\) original items has score
\[
                   R(\ell-q)+\sum_{v\ \mathrm{original\ in\ the\ set}}a_v.
\]
The second term has magnitude less than \(R\). Thus the set is
strictly feasible for \(\ell<q\), infeasible for \(\ell>q\), and
for \(\ell=q\) it is feasible precisely when its original items fit.
The full patterns are exactly \((p,R-q)\) for original full
patterns \(p\). Their extra row equation follows from the sum of
coefficients being \(m\). This proves the polytope claims and
fractional tightness.

In \(m-s\) disjoint feasible \(R\)-sets, at most \(\nu_q(I)\)
use \(q\) original items. All others need at least one extra added
item beyond \(R-q\). Counting the added items gives
\[
              (R-q)(m-s)+m-s-\nu_q(I)\le(R-q)m.
\]
Conversely put \(\delta=\delta_q(I)\) and
\(s=\lceil\delta/(R-q+1)\rceil\). Extend a maximum feasible
\(q\)-matching by \(R-q\) added items per edge. Of the remaining
\(q\delta\) original items and \((R-q)\delta\) added ones,
form \(\delta-s\) sets using \(q-1\) originals and \(R-q+1\)
added items each. The latter demand fits because
\((R-q+1)(\delta-s)\le(R-q)\delta\). This proves the first
formula. The second follows from \eqref{eq:count-R} and the identity
\(\lceil\lceil x/a\rceil/b\rceil=\lceil x/(ab)\rceil\) for
positive integers \(a,b\).

For \(q=3\) apply the identity once more. A packing into \(m+t\)
bins has at least \(m-(R-1)t\) bins of cardinality \(R\), by item
count. The same added-item count shows that at least
\(m-(R-2)(R-1)t\) of them contain three original items.
Keep these triples and pair the remaining originals.
\end{proof}

\subsection{General bin packing and the exact-volume class}

For \(R=3\) take the lift to be the identity and \(C_3=1\).
All reductions below use labelled configurations. The notation
\(\log^* x\) counts the base-two logarithms needed to reach a value
at most one.

\begin{theorem}\label{thm:transfer}
For fixed \(R\ge3\) and rational \(\varepsilon>0\) there is a
polynomial-time transformation taking an arbitrary rational bin-packing
instance \(A\) to \(I\in\mathcal B_R\) with
\[
 |s_v-1/R|<\varepsilon,\qquad m=O_R((\LP(A)+1)^8).
\]
Given a packing of \(I\) into \(m+t\) bins, one can recover in
polynomial time a packing of \(A\) into at most
\(\LP(A)+195+9216C_Rt\) bins.
\end{theorem}
\begin{proof}
Doron-Arad's reduction \cite[Theorem~1.2 and Lemma~2.3]{DoronArad2026}
produces a triple instance \(S\) with \(b=O((\LP(A)+1)^4)\).
A packing into \(b+u\) bins decodes to at most
\(\LP(A)+3+96u\) original bins. Apply the first construction in
\cref{thm:complete} to \(S\), then \cref{thm:lift} when \(R>3\),
choosing the last scale sufficiently small. Decoding in reverse
order gives \(u\le2+96C_Rt\).
\end{proof}

\begin{theorem}\label{thm:hardness}
For each fixed \(R\ge3\) there is a constant \(\eta_R>0\) such
that, for every fixed \(\varepsilon>0\), it is NP-hard on rational
instances of \(\mathcal B_R\) with \(|s_v-1/R|<\varepsilon\)
to distinguish
\[
                 \OPT=m \qquad\text{from}\qquad
                 \OPT>m+\eta_R\log^*m .
\]
\end{theorem}
\begin{proof}
Use the promise problem in \cite[Theorem~1.1]{DoronArad2026} on
\(3b\) items with sizes in \((1/4,1/2)\). In the yes case
\(\OPT=b\), and in the no case \(\OPT>b+\alpha\log^* b\)
for an absolute \(\alpha>0\). The configuration LP can be solved
in polynomial time by listing all subsets of size at most three.
Its value is at least \(b\). On a promised input a value greater than
\(b\) forces the no case. Otherwise choose a rational tolerance strictly
between zero and \(\varepsilon\) and use the augmented construction of
\cref{thm:complete} followed by the lift. The yes case gives
\(\OPT=m\), while in the no case the decoder implies
\[
             2+96 C_R(\OPT-m)>\alpha\log^* b .
\]
Since \(m=O(b^3)\), we have \(\log^*m\le\log^* b+O(1)\).
Thus a fixed sufficiently small \(\eta_R\) works for all sufficiently
large \(b\).

For bounded \(b\) decide the source problem directly. In this case
and in the earlier LP rejection branch, output a fixed yes or no
instance as appropriate. One full bin gives a yes instance. For a no
instance use \cref{prop:basic-example} and the lift, shrinking the
centered values if necessary. This has \(m=6\) and gap one, so it
suffices to choose \(\eta_R<1/\log^*6\) as well.
\end{proof}

\subsection{Growth with the pattern parameters}

\begin{corollary}\label{prop:unbounded}
For each fixed \(R\ge3\) there are constants \(c_R,c'_R>0\) such
that for all sufficiently large integers \(s\),
\[
 c_R\log^* s\ \le\ D_R(s)\ \le\ F_R(s)\ \le\ c'_R\log(s+1).
\]
The lower bound holds for rational sizes arbitrarily close to \(1/R\).
\end{corollary}
\begin{proof}
The upper bound is \eqref{eq:log-upper}. For the unconditional lower
bound we use the parameter dependence in the proof of
\cite[Section~4.2, equation~(4.2)]{DoronArad2026}. For every positive
integer \(c\) it supplies a triple instance with
\(\OPT(S)>b+c/96\) and \(\log^* b\le A(c+1)\) for an absolute
constant \(A\). Apply \cref{thm:complete,thm:lift}. Then
\[
          g(I)>\frac{c/96-2}{96 C_R},\qquad
          \log^*(Rm)\le A_R(c+1)
\]
for a constant \(A_R\ge1\), since \(m=O(b^2)\).
Here one may fix a source tolerance of \(1/12\) and shrink the
final centered values without changing any configuration.
The full-pattern matrix has at most \(Rm\) rows, so \(d(I)+1\le Rm\).
For any sufficiently large \(s\) take
\(c=\lfloor\log^*s/(2A_R)\rfloor\).
Now \(\log^*(Rm)<\log^*s\), hence \(Rm<s\). This places the
instance in the class for \(D_R(s)\) and proves the lower bound
for every sufficiently large parameter.
\end{proof}

For triples the first dimension at which the maximum gap exceeds one
is at least eleven. The twelve-column example settles the limit of
the containment argument, but leaves \(\Delta_{11}\) open. It is
also open how much the two asymptotic bounds above can be brought
closer together.

\appendix
\section{The finite enumeration}\label[appendix]{app:enumeration}

The enumeration in \cref{prop:enumeration} uses the restored directory
\texttt{anc/}. Its \texttt{code/} subdirectory contains the C++ search
\texttt{enumerate.cpp} and the Python programs. The script
\texttt{generate\_cases.py} produces the initial cases.
The programs \texttt{check\_coverage.py} and
\texttt{check\_certificates.py} check the completed cases and terminal
identities stored in \texttt{data/enumeration/}.

\subsection{Initial row data}

Fix \((k,h)\) from \eqref{eq:seven}. Enumerate each integer
\[
 k+1\le t\le\min\{3h,3(k-h)\}.
\]
Enumerate the positive integer partitions of \(3(k-h)\) and
\(3h\) into \(t\) parts, representing \(\kappa\) and
\(r\). For each pair of partitions, fix the ordering of
\(\kappa\) and enumerate every distinct alignment of the entries
of \(r\). Within rows having the same \(\kappa\) entry,
order the \(r\) entries increasingly. Thus the data record all
multisets of pairs \((\kappa_u,r_u)\) with the prescribed sums.

Next choose \(a,p_1,p_2\) in \eqref{eq:private}, subject to the
available numbers of the three row types, \(p_1+p_2\le1\), and
\eqref{eq:private-count}. Place the private double columns first and
the private pure column, if any, immediately afterwards. By simultaneously
permuting private rows and their columns, their entries can be fixed to a
diagonal block of twos followed by an optional three. All remaining rows
are nonprivate. Their coordinate sums are \(\kappa_u+r_u\), and
they are generated by all distributions of this sum among the columns with
each final column sum bounded by three. Private double columns have
remaining capacity one, a private pure column has capacity zero,
and the other columns have capacity three. A pure column whose row
also meets another column is generated among these last columns,
as in the example of \cref{prop:seven}.

This describes every possible pair \((P,\kappa)\) up to row
and column permutations. The independent program
\texttt{code/check\_coverage.py} generates the same initial set by a
different recursion. It constructs the sorted sequence of pairs
\((\kappa_u,r_u)\) directly, without separate partitions or
alignments. It checks equality of the two sets of initial cases.

\subsection{Ordering rows and columns}

Let \(\mathcal J\) be the family of all \((h-3)\)-subsets of
the nonprivate columns. For a row vector \(v\) of type
\((\kappa_u,r_u)\), define
\begin{equation}\label{eq:row-cover}
 C_u(v)=\left\{J\in\mathcal J:\sum_{j\in J}v_j>r_u\right\}.
\end{equation}
The integer \(|C_u(v)|\) is unchanged by permuting nonprivate
columns. Row types are arranged in a fixed order. Among rows of the same
type, order first by decreasing \(|C_u(v)|\), and then by increasing
lexicographic order of the row vector. Order the nonprivate columns
lexicographically by their full column vectors. During construction, this
last rule is imposed only on adjacent columns whose prefixes are identical.

These row and column rules are compatible. In a given orbit under the
allowed row and column permutations, choose a row-major lexicographically
least matrix after sorting row types and their invariant counts
\(|C_u(v)|\). Its rows with the same type and count are already
lexicographically sorted. If two adjacent nonprivate columns first differ
in the wrong order, exchanging them strictly decreases the matrix at that
first difference. Reordering rows within the same type and count can only
further decrease it. This contradicts minimality. Hence every orbit has a
representative satisfying both ordering rules.

The private double columns are left in their initially fixed order. The
resulting repeated representatives do not affect coverage of the finite
set.

\subsection{Pruning partial matrices}

The partial matrix is extended one row at a time. Every proposed row is
subject to the remaining column capacities and has support of size at
least two. The following restrictions are consequences of
\cref{lem:overlap,lem:paths}.

Each pair of columns can meet in at most one row. At most one entry two
occurs in a row, and a row cannot contain both an entry two and an entry
three. At most one pure column occurs in the entire matrix. A row cannot
be the attachment row of two private double columns. As soon as a column
has total sum three, its repeated-value edge, if present, is determined.
The directed edges of all completed columns must have indegree and
outdegree at most one, contain no directed cycle, and avoid the pure
zero row. Their endpoints cannot change when further rows are added, so
these tests are valid before the matrix is complete.

The row sets \(C_u(v)\) must eventually cover \(\mathcal J\).
For each unused row, compute an upper bound on the number of sets that
one of its permitted distributions can cover. The sum of these bounds is
an upper bound on the number of currently uncovered sets that the unused
rows could cover. A branch is discarded when this sum is too small.
Counting the same set more than once only enlarges this upper bound and
therefore preserves every possible completion. Rows are otherwise
restricted solely by the column capacities and the ordering rules above.
When \(\kappa=\one\), \cref{lem:unit-bound} is also applied
before the row enumeration.

Upon reaching a terminal matrix, the program verifies all column sums and
the full cover of \(\mathcal J\). It then performs exact elimination
on \(P\mu=\kappa\). For \(k\le11\) and \(h\le7\), there are at most
\(\binom{11}{4}=330\) target subsets and at most
\(\binom{11}{2}=55\) column pairs. The implementation uses masks
of lengths 512 and 128, respectively. Matrix entries and remaining column capacities are
at most three, and the support bounds give \(t\le15\), within
the allocated limit of 21. Rational elimination uses arbitrary
precision integer numerators and denominators.

\subsection{Integer identities at terminal matrices}

Every terminal rejection is accompanied by one of the following integer
identities. These can be checked using additions and multiplications,
independently of the elimination used to find them.

An inconsistent system supplies \(y\in\Z^t\) with
\begin{equation}\label{eq:inconsistent-certificate}
 y^TP=0,\qquad y^T\kappa\ne0.
\end{equation}
A rank-deficient matrix supplies \(z\in\Z^k\setminus\{0\}\)
with \(Pz=0\). If the unique solution has a coefficient outside
\((0,1)\), clearing denominators in the stored rational vector
\(\mu\) gives \(D\in\Z_{>0}\) and \(z\in\Z^k\) with
\(Pz=D\kappa\) and some \(z_j\notin(0,D)\). The certificate
also supplies an integer matrix \(B\) and a positive diagonal matrix
\(D'\) satisfying
\begin{equation}\label{eq:left-inverse}
 BP=D'.
\end{equation}
This proves full column rank and the uniqueness of \(\mu=z/D\).

The final possible restriction is that \(\ker P^T\) contain a
vector with distinct coordinates. This fails precisely when some pair of
coordinates agrees throughout the kernel. Indeed, if no such pair exists,
each equality cuts out a proper hyperplane in \(\ker P^T\), and
a finite union of proper real hyperplanes cannot cover that vector space.
A forced equality can be demonstrated by
\[
 Pz=q(e_u-e_v),\qquad z\in\Z^k,\quad q\in\Z_{>0}.
\]
The seven complete calculations require only
\eqref{eq:inconsistent-certificate}, rank deficiency, and
\eqref{eq:left-inverse}. Their totals are respectively
\(113\,139\), \(72\), and \(45\).

\begin{table}[ht]
\centering
\caption{Complete finite exclusions. The second column counts initial
row-data assignments, including the choices of private rows. The third
counts terminal matrices with an integer exclusion.}
\label{tab:enumeration}
\begin{tabular}{rrrr}
\toprule
\((k,h)\)&Initial cases&Terminal matrices&Surviving matrices\\
\midrule
\((8,5)\)&88&0&0\\
\((9,5)\)&692&0&0\\
\((10,5)\)&1,889&90&0\\
\((10,6)\)&648&0&0\\
\((11,5)\)&3,035&18,231&0\\
\((11,6)\)&3,035&93,381&0\\
\((11,7)\)&332&1,554&0\\
\midrule
Total&9,719&113,256&0\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Completion and reproduction}

Each initial case is assigned an integer identifier. Its terminal matrices
carry that identifier, and the search writes a completion line for the case.
The program writes its final totals only after its assigned
set of cases has been exhausted. For \((11,6)\), the initial cases
are divided into four disjoint sets by their identifiers modulo four.
All other parameter pairs are calculated in a single set. The coverage
checker verifies that every initial identifier occurs in exactly one
completed calculation. The integer checker verifies each terminal identity
and compares the rejection counts with the corresponding completion record.

From the root of the extracted source archive, run
\begin{verbatim}
cd anc
python3 restore_files.py
python3 code/check_all.py
\end{verbatim}
The restoration script verifies the file hashes, reassembles the large
certificate files, and restores the C++ filename and empty streams.
The checker then verifies the supplied integer identities, the initial-case coverage, the
exact examples, and the small remainders from \cref{sec:integral}.
For \(k\le5\) the window \eqref{eq:window} permits the tuples
\[
 (k,h,t)\in\{(2,1,3),(4,2,5),(4,2,6),(5,2,6),(5,3,6)\}.
\]
The case \(h=1\) is a single zero-sum triple. For the other cases,
\texttt{code/check\_low\_dimensions.py} enumerates the three pairs
\((t,k)=(5,4),(6,4),(6,5)\), testing all positive integral remainders
with positive complements and total divisible by three. It verifies
zero-sum decompositions for the admissible remainders.
Checking initial cases and terminal identities alone does not test
the intervening search. The command
\begin{verbatim}
python3 code/reproduce.py --output reproduction --workers 4
\end{verbatim}
regenerates all seven calculations in a new output directory and checks
the resulting terminal identities and initial-case coverage.
It requires a C++17 compiler, the Boost headers, and Python 3.10 or later.
Checking the supplied data requires only the standard library of Python 3.10 or later, with assertions enabled.

The representative matrix for \(\Excl(12,6)\) in
\cref{prop:obstruction}, its distinct integer values, and its
fractional coefficients are included in \texttt{data/examples/}.
The example program checks the complete pattern list, rank,
coefficients, capacities and displayed matchings. It also verifies the five edges and fractional degrees in
\cref{thm:strict} and the seven-type example of \cref{prop:seven}.

\printbibliography
\end{document}